\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={The Bradley-Terry Score Equations II: Canonical Forms and Aomoto Cohomology},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\OS}{\mathrm{OS}}
\newcommand{\OSb}{\overline{\mathrm{OS}}}
\newcommand{\dlog}{\operatorname{dlog}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\dR}{\mathrm{dR}}

\title[The Bradley--Terry score equations II]{The Bradley--Terry Score Equations II:\\ Canonical Forms and Aomoto Cohomology}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
The score equations of the Bradley--Terry model on a connected comparison graph with positive edge totals are the critical equations of a
product of powers of linear forms, and for generic scores their complex solutions are counted by the bounded chambers of a real
arrangement of hyperplanes. We determine exactly when the canonical forms of these chambers give a basis of the top
Aomoto cohomology at the exponents of the score equations. Fix the item normalised to $1$. Each cut of the graph into
two connected parts gives a pair of opposite facets of the polytope of attainable scores, and the forms fail to be a
basis precisely on the hyperplanes of those facets on which the side containing the normalised item loses every
comparison across the cut. When every pair is compared these are $2^{n-1}-1$ hyperplanes, half of the facet
hyperplanes. At a general point of each of them, the dimension lost is the product of the numbers of bounded chambers
of the two induced graphs; where several meet and no other connected-set score equation vanishes, we bound the loss and determine it when the corresponding facet sets are pairwise incomparable. The cohomology itself does not drop: by a recent nonresonance theorem of Xie, whose hypothesis we verify
with an explicit weight, its top degree has the same dimension at every score vector. That theorem is needed only on a
set of codimension at least two; without it the basis criterion holds for trees, cycles, complete graphs and all but
three connected graphs on at most five items. When every pair is compared, the closures of the bounded chambers in
absolute coordinates are order polytopes indexed by ordered set partitions, and we give explicit formulas for their forms. Finally, where the number of solutions off the arrangement equals the number of bounded chambers and all these solutions are simple, Lam's combinatorial intersection form at the score exponents is, up to sign, a
sum over the solutions of the score equations; we locate its poles on the other facet hyperplanes, and obtain the
pushforward of each chamber form under the score map.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The model, the arrangement and the chamber forms}
In the Bradley--Terry model item $i$ beats item $j$ with probability
$\theta_i/(\theta_i+\theta_j)$. Let $\Gamma$ be a connected graph on
$[n]=\{1,\dots,n\}$, $n\ge2$, with a positive real number $m_e$ on each edge $e$:
the pair $e$ is compared $m_e$ times. The expected number of wins of item $i$ is
\[
W_i(\theta)=\sum_{k\sim i}m_{ik}\,\frac{\theta_i}{\theta_i+\theta_k},
\]
and the score equations $W(\theta)=w$ ask that it equal the observed number $w_i$.
A \emph{score vector} is a point $w\in\C^n$ with $\sum_iw_i=m(\Gamma)$, where
$m(\Gamma')=\sum_{e\in\Gamma'}m_e$ for a subgraph $\Gamma'$. The earlier paper
\cite{G} counts the complex solutions: for generic $w$ there are $\beta(\Gamma)$ of
them, whatever the $m_e$, and $\beta(K_n)=a(n-1)$ is the ordered Bell number,
$1,3,13,75,541$ for $n=2,\dots,6$.

The count comes from an arrangement of hyperplanes. Let $\cA_\Gamma\subset\C^n$ be
the central arrangement of the hyperplanes $x_i=0$ $(i\in[n])$ and $x_i+x_j=0$
$(ij\in\Gamma)$. Put $\theta_n=1$ and $t=(\theta_1,\dots,\theta_{n-1})$, $t_n=1$. The
slice $x_n=1$ of $\cA_\Gamma$ is the affine arrangement $\cD_\Gamma\subset\C^{n-1}$ of
the hyperplanes
\[
t_i=0\ \ (i<n),\qquad t_i+t_j=0\ \ (ij\in\Gamma,\ i<j<n),\qquad t_i+1=0\ \ (in\in\Gamma);
\]
it is real and essential, and $\beta(\Gamma)$ is the number of its bounded chambers.
We write $\cA_n$, $\cD_n$ for the complete graph; they do not depend on the $m_e$. The
\emph{round robin} is the complete graph with positive weights $m_e$, and the \emph{unit round
robin} has every $m_e=1$. The score equations are the critical equations of the master function
\begin{equation}\label{eq:phi}
\varphi_w=\prod_{i<n}t_i^{-w_i}\prod_{ij\in\Gamma}(t_i+t_j)^{m_{ij}}\qquad(t_n=1),\qquad
\omega_w=\dlog\varphi_w ,
\end{equation}
since $t_i\,\partial\log\varphi_w/\partial t_i=W_i(t)-w_i$. So the exponents are
\begin{equation}\label{eq:exp}
a_{x_i}=-w_i\quad(i\in[n]),\qquad a_{x_i+x_j}=m_{ij}\quad(ij\in\Gamma),
\end{equation}
where $-w_n$ is the exponent of the hyperplane at infinity of the slice; they sum
to $0$.

Each bounded chamber $P$ of $\cD_\Gamma$ is the interior of a polytope and has a
canonical form $\Omega_P$ \cite{AHBL}: the unique rational $(n-1)$-form with simple
poles along the facet hyperplanes of $P$, no other poles, and residue on each facet
equal to the canonical form of the facet. We call the $\Omega_P$ the \emph{chamber
forms}. They are logarithmic forms on the complement of $\cD_\Gamma$, that is, elements
of the top degree of its Orlik--Solomon algebra $\OS^\bullet(\cD_\Gamma)$ \cite{EL}.
Multiplication by $\omega_w$ makes this algebra a complex, the Aomoto complex, and we
write
\[
H^{n-1}(w)=\OS^{n-1}(\cD_\Gamma)\big/\omega_w\wedge\OS^{n-2}(\cD_\Gamma)
\]
for its top cohomology. For generic exponents on an arrangement this space has
dimension $\beta$ and the canonical forms of the bounded chambers are a basis of it
(Eur and Lam \cite[Theorem~5.2]{EL}; Bailet and Yoshinaga \cite{BY} with
Yoshinaga \cite{Yos}). The exponents \eqref{eq:exp} are far from generic: the edge
exponents are fixed, and only $w$ varies. This paper asks three questions. For which
score vectors $w$ are the chamber forms a basis of $H^{n-1}(w)$? What are they? And
what do the score equations look like in that basis?

\emph{The series.} This paper is one of four on the score map of the Bradley--Terry model, read in
this order: the number of its complex solutions \cite{G}, the canonical forms of the bounded
chambers that count them (this paper), the score map at the boundary of its fibres \cite{B}, and its
real solutions inside the score polytope \cite{R}. Edge totals are arbitrary and positive unless
specified. A round robin requires the complete graph. A unit round robin also fixes every total at
one; it is named wherever it is needed, as in the explicit hyperplanes of Theorem~\ref{thm:basis},
the determinant of Theorem~\ref{thm:trace} and most examples of Sections~\ref{sec:trace}
and~\ref{sec:comp}. Section~\ref{sec:forms} concerns the arrangement alone, which does not depend on the $m_e$.

\subsection{Results}
For $S\subseteq[n]$ put
\begin{equation}\label{eq:ell}
\ell_S(w)=m(\Gamma[S])-\sum_{i\in S}w_i,\qquad H_S=\{w:\ \ell_S(w)=0\},
\end{equation}
where $\Gamma[S]$ is the induced subgraph. On $H_S$ the items of $S$ together win
exactly their comparisons among themselves, and none against the other items.
For a graph the sets $S$ have to be sorted by connectivity.

\begin{definition}\label{def:sets}
Let $\cC$ be the set of $U$ with $\emptyset\ne U\subsetneq[n]$ and $\Gamma[U]$ connected,
and write $S^c=[n]\setminus S$. A set $S\in\cC$ with $n\in S$ is a \emph{facet set} if
$\Gamma[S^c]$ is connected, and an \emph{open set} if it is not. A set $T\in\cC$ with
$n\notin T$ is a \emph{pole set}.
\end{definition}

The attainable expected scores fill the interior of the zonotope
$Z_{\Gamma,m}=\sum_{ij\in\Gamma}m_{ij}[e_i,e_j]$ \cite[Theorem~1.2]{G}. Its facet
hyperplanes are the $H_S$ with $\Gamma[S]$ and $\Gamma[S^c]$ both connected
(Proposition~\ref{prop:facets}). So the facet sets give the facets of $Z_{\Gamma,m}$ on
which the side of the cut containing $n$ loses every comparison across the cut, and
the open sets give faces of codimension at least two. A complete graph has no open
sets.

The cohomology does not jump, but the chamber forms do: they fail to be a basis on exactly one
facet hyperplane from each pair of opposite facets of $Z_{\Gamma,m}$. A cut of $\Gamma$ into two
connected sides $S\ni n$ and $S^c$ gives the two parallel facet hyperplanes $H_S$ and $H_{S^c}$
(Lemma~\ref{lem:distinct}). The forms fail on $H_S$, where the side containing the normalised item
loses every comparison across the cut. On $H_{S^c}$ they remain a basis at every point where $\ell_T\ne0$ for each other facet set $T$. So the normalisation picks the
losing side.

\begin{theorem}\label{thm:graphs}
Let $\Gamma$ be a connected graph with positive numbers $m_e$ on its edges.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For every facet set $S$ and every $w\in H_S$, the chamber forms are not a basis of
$H^{n-1}(w)$. At a general point of $H_S$ their classes span a subspace of dimension
$\beta(\Gamma)-\beta(\Gamma[S])\,\beta(\Gamma[S^c])$ of the space $H^{n-1}(w)$, which has
dimension $\beta(\Gamma)$ there.
\item For every score vector $w$, the Aomoto complex $(\OSb^\bullet,\omega_w\wedge)$ has
no cohomology below the top degree, and $\dim H^{n-1}(w)=\beta(\Gamma)$.
\item For every score vector $w$, the chamber forms are a basis of $H^{n-1}(w)$ if and
only if $\ell_S(w)\ne0$ for every facet set $S$.
\end{enumerate}
\end{theorem}

\emph{What rests on Xie's theorem.} Part (b) at every score vector, which is Theorem~\ref{thm:nonres},
and with it part (c) at the points of the set $B'(\Gamma)$ of Corollary~\ref{cor:Bprime}, rest on a
nonresonance theorem of Xie for rank-one local systems \cite[Theorem~1.4]{Xie}, a preprint
of 2026 that, as far as we know, has not yet appeared in a journal, and on the comparison of
local-system cohomology with the Aomoto complex by Esnault, Schechtman and Viehweg \cite{ESV}, in the
form of Schechtman, Terao and Varchenko \cite[Theorem~4.1, Corollary~4.2]{STV}. We apply both as
stated and only check their hypotheses. After the exponents are scaled by a small positive number,
Xie's hypothesis is verified by the weight $\deg_\Gamma(i)$ on $x_i=0$ and $-2$ on each edge
hyperplane, whose sum over the hyperplanes through a flat of exponent zero is the size of a cut of
$\Gamma$. Without these sources, Propositions~\ref{prop:dim} and~\ref{prop:crit} give (b) and (c)
outside a set of codimension at least two (Corollary~\ref{cor:Bprime}). Part (a), and part (c) at every
other score vector, do not use them, and Appendix~\ref{sec:blocks} proves (c) without them for trees,
cycles, complete graphs and all but three connected graphs on at most five items
(Theorem~\ref{thm:cases}); for the three remaining graphs (Example~\ref{ex:five}) part (c) rests on
Theorem~\ref{thm:nonres}. Theorem~\ref{thm:meet} uses these sources only in the case noted after it.
Theorem~\ref{thm:basis} (the round robin has no open sets), Theorems~\ref{thm:rank}
and~\ref{thm:polerank}, and Sections~\ref{sec:trace} and~\ref{sec:push} do not use them.

\emph{One cut.} In the unit round robin on three items, normalise item $3$ and cut it off from
$\{1,2\}$. The facet hyperplane $H_{\{3\}}$ is the line $w_1+w_2=3$, on which item $3$ loses
both its comparisons; the opposite one, $H_{\{1,2\}}$, is the line $w_1+w_2=1$, on which it wins
both. Along both lines $H^2(w)$ keeps the dimension $\beta(K_3)=3$
(Section~\ref{sec:roundrobin}). At a general point of $H_{\{3\}}$ the three chamber forms span only a plane, since
$\kappa_{\{3\}}=\beta(K_1)\,\beta(K_2)=1$: a combination of them becomes exact. On $H_{\{1,2\}}$ they
remain a basis away from $w_1=2$ and $w_2=2$. Along this line the matrix of Lam's pairing of the chamber forms
(Theorem~\ref{thm:trace} below) has a simple pole (Section~\ref{sec:n3}). Had item $1$ been
normalised, the two lines would exchange their roles at general points.

For the round robin every nonempty proper subset induces a connected graph, so the facet sets are
all $S$ with $n\in S\subsetneq[n]$. For the
unit round robin $\ell_S(w)=\binom{|S|}2-\sum_{i\in S}w_i$, and the $H_S$ with
$\emptyset\ne S\subsetneq[n]$ are the $2^n-2$ facet hyperplanes of the permutohedron
$\Pi_n$, the closure of the set of expected scores.

\begin{theorem}\label{thm:basis}
For the round robin on $n$ items and a score vector $w$, the $a(n-1)$ chamber forms
are a basis of $H^{n-1}(w)$ if and only if $\ell_S(w)\ne0$ for every $S$ with
$n\in S\subsetneq[n]$. For the unit round robin, in terms of $w_1,\dots,w_{n-1}$ these
$2^{n-1}-1$ hyperplanes are $\sum_{i\in T}w_i=\binom n2-\binom{n-|T|}2$ for
$\emptyset\ne T\subseteq[n-1]$.
\end{theorem}

So, for the unit round robin, the chamber forms are a basis at every $w$ in the interior of
$\Pi_n$, and at every real $w$ with $w_i<0$ for all $i<n$ (Corollary~\ref{cor:regions}), where all solutions of
the score equations are real \cite[Corollary~1.5]{G}. The other half of the facet
hyperplanes, those with $n\notin S$, appears in Theorem~\ref{thm:trace}. Which half is
which depends on the item normalised to $1$.

Where several facet hyperplanes meet, the span of the chamber forms drops further.

\begin{theorem}\label{thm:meet}
Let $R$ be a nonempty set of facet sets and $w_0$ a score vector with $\ell_S(w_0)=0$ for
$S\in R$ and $\ell_U(w_0)\ne0$ for every other $U\in\cC$. Put $K=\sum_{S\in R}\kappa_S$, with
$\kappa_S=\beta(\Gamma[S])\,\beta(\Gamma[S^c])$, and let $L$ be the largest number of members
of $R$ forming a chain under inclusion. Then the classes of the chamber forms span a
subspace of $H^{n-1}(w_0)$ of codimension $\Delta$ with
\[
\lceil K/L\rceil\le\Delta\le K .
\]
In particular $\Delta=K$ when the members of $R$ are pairwise incomparable.
\end{theorem}

The theorem uses part (b) of Theorem~\ref{thm:graphs} only when the members of $R$ cover
every vertex and every edge of $\Gamma$. For nested sets the drop is in general smaller
than $K$; Remark~\ref{rem:nestedobs} records a formula that fits every computed value, and
that the companion manuscripts prove for complete graphs \cite[Theorem~5.5]{B} and for
cycles \cite[Corollary~B.2]{R}.

To compute with the basis one needs the forms themselves.
For the round robin the bounded chambers are known \cite[Corollary~2.6]{G}. They are
the sets $C_B$, for $B=(B_1,\dots,B_k)$ an ordered set partition of $[n-1]$, on which
$t_i=\epsilon_ir_i$ with $\epsilon_i=(-1)^{k+1-g}$ for $i\in B_g$ and $r_i>0$, and
$r_i<r_j$ whenever $i\in B_g$, $j\in B_{g+1}$, and $r_i<1$ on $B_k$. In the coordinates
$r$ the closure of $C_B$ is the order polytope \cite{StanleyPoset} of the poset
$P_B=B_1\oplus\cdots\oplus B_k$ in which every element of $B_g$ lies below every
element of $B_{g+1}$. Write $\Omega_B$ for the canonical form of $C_B$ with the standard
orientation of $\R^{n-1}$.

\begin{theorem}\label{thm:forms}
Let $B$ be an ordered set partition of $[n-1]$. Then
$\Omega_B=R_B(\epsilon t)\,dt_1\wedge\cdots\wedge dt_{n-1}$ with
\[
R_B(r)=\sum_{\sigma}\frac{1}{r_{\sigma(1)}\,(r_{\sigma(2)}-r_{\sigma(1)})\cdots(r_{\sigma(n-1)}-r_{\sigma(n-2)})\,(1-r_{\sigma(n-1)})},
\]
the sum over the $\prod_g|B_g|!$ linear extensions $\sigma$ of $P_B$. The same function
is a sum of $\prod_{|B_g|\ge2}|B_g|(|B_g|-1)$ products indexed by a first and a last
element of each block (Proposition~\ref{prop:block}); it is a product over the pieces
between singleton blocks (Corollary~\ref{cor:single}); and $\Omega_B$ is an integer
combination of products of the forms $\dlog f$, $f$ running over the linear forms of
$\cD_n$ (Proposition~\ref{prop:os}).
\end{theorem}

The last results concern the score equations themselves. Write
$\Omega_P=h_P\,dt_1\wedge\cdots\wedge dt_{n-1}=\hat h_P\,du_1\wedge\cdots\wedge du_{n-1}$
with $u=\log t$, so $\hat h_P=h_P\prod_{i<n}t_i$, and let
$J_W=(\partial W_i/\partial u_j)_{i,j<n}$ be the Jacobian of the score map. Lam
\cite{Lam} attaches to the matroid of an arrangement a bilinear form
$\langle\cdot,\cdot\rangle^{\dR}$ on its Orlik--Solomon algebra, a sum over flags of flats
with coefficients that are rational functions of the exponents
(Section~\ref{sec:trace}).

\begin{theorem}\label{thm:trace}
Let $w$ be a score vector at which the score equations have exactly $\beta(\Gamma)$
solutions in the complement of $\cD_\Gamma$, all nondegenerate; for instance any real
$w$ with $w_i<0$ for all $i<n$. Then for all bounded chambers $P$, $Q$,
\[
\sum_{p}\frac{\hat h_P(p)\,\hat h_Q(p)}{\det J_W(p)}
=\sum_{p}\frac{h_P(p)\,h_Q(p)}{\det\Hess_t\log\varphi_w(p)}
=(-1)^{n-1}\,\langle\Omega_P,\Omega_Q\rangle^{\dR}\big|_{a=a(w)},
\]
the sums over the solutions $p$, and the right side is regular at the exponents $a(w)$
of \eqref{eq:exp}. As a function of $w$ its poles lie on the hyperplanes $H_T$ of the pole
sets $T$ with $\Gamma[T^c]$ connected, and each of these hyperplanes carries a pole of some
entry. For the unit round robin the determinant of the matrix
$\bigl(\langle\Omega_B,\Omega_{B'}\rangle^{\dR}\bigr)$ is
\[
\pm\,c_n\prod_{n\in S\subsetneq[n]}\ell_S^{\,m_S}\Big/\prod_{\emptyset\ne T\subseteq[n-1]}\ell_T^{\,m_T},
\qquad m_S=a(|S|-1)\,a(n-|S|-1),
\]
with the positive rational constant $c_n$ of Proposition~\ref{prop:cn}; $c_3=1$, $c_4=4^{-3}$
and $c_5=4^{-30}6^{-10}$.
\end{theorem}

The left side is the trace of the function $\hat h_P\hat h_Q/\det J_W$ over the fibre of
the score map. So in the chamber basis the score equations carry a symmetric matrix $G$ of
rational functions of the scores. On a facet hyperplane $H_S$ of a facet set it has rank
$\beta(\Gamma)-\kappa_S$ at a general point. Its poles lie on the other half of the facet
hyperplanes of $Z_{\Gamma,m}$, the $H_T$ of the pole sets $T$ with $\Gamma[T^c]$ connected, on
which the side of the cut not containing $n$ loses every comparison across the cut
(Proposition~\ref{prop:facets}); there the poles are simple and their coefficient, the
restriction of $\ell_TG$, has rank $\kappa_T=\beta(\Gamma[T])\,\beta(\Gamma[T^c])$ at a general
point (Theorem~\ref{thm:polerank}). Elsewhere solutions of the score equations may collide inside
the complement, but no pole appears. For $n=3$ the matrix is written out in
Section~\ref{sec:n3}. The identity extends to all pairs of forms, and with the form
$\bigwedge_i\dlog t_i$ it computes the pushforward of each chamber form under the score map
(Theorem~\ref{thm:push}); for the unit round robin,
\[
W_*\Omega_B=\prod_{i<n}\epsilon_i\sum_\sigma\frac{dw_1\wedge\cdots\wedge dw_{n-1}}
{\prod_{k=1}^{n-1}\bigl(w_{\sigma(1)}+\cdots+w_{\sigma(k)}-\binom k2\bigr)},
\]
the sum over the linear extensions $\sigma$ of $P_B$.

\subsection{Related work, and how the sources are used}
Canonical forms of polytopes, their additivity over triangulations and the forms of
simplices and products are due to Arkani-Hamed, Bai and Lam \cite{AHBL}; the
triangulation of an order polytope by linear extensions is Stanley's
\cite{StanleyPoset}. Eur and Lam \cite{EL} define canonical forms of the topes of an
oriented matroid inside the Orlik--Solomon algebra, show that they are integral and
that the bounded ones are a basis of the top Aomoto cohomology for generic exponents,
and identify them with Yoshinaga's chamber basis \cite{Yos}. Bailet and Yoshinaga
\cite{BY} obtain the vanishing of the lower cohomology, with the bounded chambers in
top degree, under a nonresonance condition at infinity only. The combinatorial
intersection form, its Gram determinant and its equality with a sum over critical
points are Lam's \cite{Lam}; he credits the last also to Mizera and to
Matsubara-Heo and relates it to work of Varchenko. The description of the zonotope
by inequalities is a case of Postnikov's \cite[Proposition~6.3]{Pos}.
The likelihood is a stringy integral of Arkani-Hamed, He and Lam \cite{AHL}: with $t_n=1$,
$\int\prod_{i<n}t_i^{\alpha'w_i}\prod_{ij\in\Gamma}(t_i+t_j)^{-\alpha'm_{ij}}\prod_{i<n}dt_i/t_i$
over the positive orthant, and the Minkowski sum of the Newton polytopes of its regulating
polynomials is the projection of $Z_{\Gamma,m}$ to $w_1,\dots,w_{n-1}$. The score map is their scattering-equation map, which they state is a
diffeomorphism from the positive orthant onto the interior of that polytope pushing
$\bigwedge_i\dlog t_i$ forward to its canonical form \cite[Claim~4]{AHL}; Sturmfels and Telen
\cite{ST} relate likelihood and scattering equations in general. The vanishing of the cohomology of rank-one local systems outside the
middle degree has a long history; Cohen, Dimca and Orlik \cite{CDO} give a condition in terms of
resonant flats, which Xie \cite{Xie} weakens to the combinatorial condition we use. The
comparison of local-system cohomology with the Aomoto complex is due to Esnault, Schechtman and
Viehweg \cite{ESV} and Schechtman, Terao and Varchenko \cite{STV}.

The general picture behind Theorems~\ref{thm:graphs} and~\ref{thm:basis} is in these
sources: for a real arrangement the canonical forms of the bounded chambers are a basis
when the exponent is nonzero at every dense flat at infinity, and the Gram determinant
vanishes on certain flats at infinity and has its poles on the others. What is specific
to $\cA_\Gamma$, and what we did not find in the literature (our search was a screen, not an
exhaustive one), is: the formulas of Theorem~\ref{thm:forms}; the dense flats and their reading
in terms of the polytope of scores; the necessity of the sufficient condition for the round
robin; for graphs, the split into facet and open sets, Theorem~\ref{thm:graphs}, the weight
that verifies Xie's condition, the set $B'$ and the reduction to blocks; the ranks on facet and
pole hyperplanes and where facet hyperplanes meet, and the exact location of the poles; the
reading of the sum over critical points as a trace over the fibre, with its sign; the constant
$c_n$; the pushforward formulas; and the computations for small graphs.

Besides the dependence on Xie's theorem and the comparison theorem, set out after
Theorem~\ref{thm:graphs}, three points about the use of the sources should be stated plainly.
First, the ``if'' direction of the basis statements chains three results: the theorem
of Bailet and Yoshinaga, Yoshinaga's chamber basis, and Eur and Lam's identification
of that basis with the canonical forms. Bailet and Yoshinaga state an isomorphism between
the top cohomology and the free module on the bounded chambers; that it is the natural map
from the span of the bounded chambers is what their proof gives, in our reading.
Second, Lam states the results of his Section~7 under a standing assumption that no
exponent of a connected flat is an integer. When the $m_e$ are integers, as when
they count comparisons, this fails at every $w$, since each edge hyperplane then has an
integer exponent. We use those results as identities between rational functions of the
exponents on the hyperplane $\sum a=0$, and specialise them where both sides are regular.
That they are such identities is our reading of their proofs and of Lam's remarks on working
over the field of fractions; it is not a statement we found in the source. (The nested-set
form of the pairing used in Lemma~\ref{lem:nested}, Lam's Proposition~10.29, is stated over
the field of fractions and needs no such reading.)
Third, the sign $(-1)^{n-1}$ in Theorem~\ref{thm:trace} is not in the source's
statement as we read it; Remark~\ref{rem:sign} explains where it comes from.

\section{The canonical form of a bounded chamber of the round robin}\label{sec:forms}

For a full-dimensional polytope $Q\subset\R^d$ with the standard orientation write
$\Omega(Q)=R_Q\,dx_1\wedge\cdots\wedge dx_d$ for its canonical form; then $R_Q>0$ on the
interior. Two facts from \cite{AHBL} are used. (F1) The simplex
$\{\alpha\le y_1\le\cdots\le y_d\le\beta\}$ has canonical form
$(\beta-\alpha)\,dy/\bigl((y_1-\alpha)(y_2-y_1)\cdots(\beta-y_d)\bigr)$; this follows
from the standard simplex \cite{AHBL} by a unimodular change of variables
and a scaling. (F2) Canonical forms are additive over a triangulation in which every
simplex carries the ambient orientation \cite{AHBL}; the residues along an
interior wall come from the two simplices on either side, which induce opposite
orientations on the wall, and cancel.

\subsection{The sum over linear extensions}

\begin{proposition}\label{prop:linext}
For every ordered set partition $B$ of $[n-1]$, the canonical form of the order polytope
$\mathcal O(P_B)$ in the coordinates $r$ is
\[
\Omega(\mathcal O(P_B))=\sum_{\sigma}\frac{dr_1\wedge\cdots\wedge dr_{n-1}}{r_{\sigma(1)}\,(r_{\sigma(2)}-r_{\sigma(1)})\cdots(r_{\sigma(n-1)}-r_{\sigma(n-2)})\,(1-r_{\sigma(n-1)})},
\]
the sum over the linear extensions $\sigma$ of $P_B$. In $t$,
$\Omega_B=R_B(\epsilon t)\,dt_1\wedge\cdots\wedge dt_{n-1}$ where $R_B$ is the coefficient
above; with respect to the orientation $dr_1\wedge\cdots\wedge dr_{n-1}$ instead, the form
carries the sign $\prod_i\epsilon_i$.
\end{proposition}

\begin{proof}
The simplices $\{0\le r_{\sigma(1)}\le\cdots\le r_{\sigma(n-1)}\le1\}$, one for each linear
extension, triangulate the order polytope \cite{StanleyPoset}. Apply (F1) with
$\alpha=0$, $\beta=1$ and (F2). The form must be written with the fixed
$dr_1\wedge\cdots\wedge dr_{n-1}$: writing $dr_{\sigma(1)}\wedge\cdots\wedge dr_{\sigma(n-1)}$
would multiply each term by the sign of $\sigma$, and the residues along the walls inside
a block would then add instead of cancelling. The map $r=\epsilon t$ is linear with
determinant $\prod\epsilon_i$, which gives the last statement.
\end{proof}

For $n=3$ and $B=(\{1,2\})$ the two terms add up to
$1/(r_1r_2(1-r_1)(1-r_2))$, the form of the square. With the permutation signs the sum
would be $(2r_1r_2-r_1-r_2)/(r_1r_2(1-r_1)(r_1-r_2)(1-r_2))$, with a pole on the wall
$r_1=r_2$.

\subsection{A block formula and the numerators}

\begin{lemma}\label{lem:anti}
For $\alpha<\beta$ and $m\ge0$ variables $y_1,\dots,y_m$,
\[
\sum_{\pi\in S_m}\frac{1}{(y_{\pi(1)}-\alpha)(y_{\pi(2)}-y_{\pi(1)})\cdots(\beta-y_{\pi(m)})}
=\frac{(\beta-\alpha)^{m-1}}{\prod_{i=1}^m(y_i-\alpha)(\beta-y_i)} .
\]
\end{lemma}

\begin{proof}
Multiply by $\beta-\alpha$. The left side becomes the sum of the forms (F1) of the
simplices triangulating the cube $[\alpha,\beta]^m$, that is the form of the cube by
(F2). The right side is the product of the forms
$(\beta-\alpha)/((y_i-\alpha)(\beta-y_i))$ of the segments, which is the form of the
product \cite{AHBL}. For $m=0$ both sides are $1/(\beta-\alpha)$.
\end{proof}

\begin{proposition}[block formula]\label{prop:block}
For each block choose a first element $f_g$ and a last element $l_g$, with $f_g=l_g$ when
$|B_g|=1$ and $f_g\ne l_g$ otherwise. Put $r_{l_0}=0$ and $r_{f_{k+1}}=1$, and
$I_g=1$ if $|B_g|=1$, and otherwise
\[
I_g=\frac{(r_{l_g}-r_{f_g})^{|B_g|-3}}{\prod_{a\in B_g\setminus\{f_g,l_g\}}(r_a-r_{f_g})(r_{l_g}-r_a)} .
\]
Then
\[
R_B=\sum_{(f_g,l_g)_g}\ \prod_{g=1}^kI_g\ \prod_{g=0}^{k}\frac1{r_{f_{g+1}}-r_{l_g}} ,
\]
a sum of $\prod_{|B_g|\ge2}|B_g|(|B_g|-1)$ terms, and a product of transfer matrices
indexed by the first and last elements of consecutive blocks.
\end{proposition}

\begin{proof}
Group the linear extensions of Proposition~\ref{prop:linext} by the first and last
element of each block. The factors between blocks are the displayed
$1/(r_{f_{g+1}}-r_{l_g})$; inside a block the remaining elements are ordered freely
between $r_{f_g}$ and $r_{l_g}$, and Lemma~\ref{lem:anti} with $\alpha=r_{f_g}$,
$\beta=r_{l_g}$ sums them to $I_g$.
\end{proof}

\begin{corollary}[singleton factorisation]\label{cor:single}
If $B_g=\{s\}$, then
$R_B=\dfrac{1}{r_s(1-r_s)}\cdot R_{<}\cdot R_{>}$, where $R_<$ is the coefficient of the
form of the order polytope of $B_1\oplus\cdots\oplus B_{g-1}$ scaled into $[0,r_s]$ and
$R_>$ that of $B_{g+1}\oplus\cdots\oplus B_k$ scaled into $[r_s,1]$. In particular, when
all blocks are singletons $C_B$ is a simplex and $R_B$ is the reciprocal of the product
of its facet forms.
\end{corollary}

\begin{proof}
Every linear extension passes through $s$, so the sum of Proposition~\ref{prop:linext}
is the product of the sums below and above $s$. By (F1) and (F2) for the scaled
polytopes these are $R_</r_s$ and $R_>/(1-r_s)$.
\end{proof}

Write $R_B=N_B/\prod(\text{facet forms})$. The facets of $C_B$ are $r_i=0$ $(i\in B_1)$,
$r_j=r_i$ $(i\in B_g,\ j\in B_{g+1})$ and $r_i=1$ $(i\in B_k)$, so there are
$|B_1|+|B_k|+\sum_g|B_g||B_{g+1}|$ of them, and $\deg N_B$ is at most that number minus
$n$. The numerators, in $r$, are as follows.

\begin{center}\small
\begin{tabular}{lll}
\toprule
$n$ & $B$ (up to relabelling) & $N_B$\\
\midrule
3 & $(\{1\},\{2\})$, $(\{1,2\})$ & $1$, $1$\\
4 & $(\{1\},\{2\},\{3\})$, $(\{1,2,3\})$ & $1$, $1$\\
4 & $(\{1\},\{2,3\})$, $(\{1,2\},\{3\})$ & $1-r_1$, $r_3$\\
5 & $(\{1\},\{2\},\{3,4\})$, $(\{1\},\{2,3\},\{4\})$, $(\{1\},\{2,3,4\})$ & $1-r_2$, $r_4-r_1$, $(1-r_1)^2$\\
5 & $(\{1,2\},\{3\},\{4\})$, $(\{1,2,3\},\{4\})$, $(\{1,2,3,4\})$ & $r_3$, $r_4^2$, $1$\\
5 & $(\{1,2\},\{3,4\})$ & an irreducible cubic\\
\bottomrule
\end{tabular}
\end{center}
In the last row the numerator is
$r_1r_2r_3+r_1r_2r_4-r_1r_2-r_1r_3r_4-r_2r_3r_4+r_3r_4$, which is irreducible over $\Q$.
Every numerator in the table that factors does so by Proposition~\ref{prop:block}: when
no two blocks of size at least two are adjacent, $N_B$ is the product, over the blocks $B_g$
with $|B_g|\ge2$, of $(r_{\beta}-r_{\alpha})^{|B_g|-1}$, where $r_\alpha$ and $r_\beta$ are the
coordinates of the singleton blocks just before and just after $B_g$, with $r_\alpha=0$ if
$g=1$ and $r_\beta=1$ if $g=k$. These differences between successive singleton or endpoint
coordinates need not be facet forms: for $B=(\{1\},\{2,3\},\{4\})$ the numerator $r_4-r_1$
vanishes on the closure of $C_B$ only on the segment $r_1=r_2=r_3=r_4$. The irreducible factors
of higher degree come from runs of consecutive blocks of size at least two.

\subsection{The forms in the Orlik--Solomon algebra}
Under the isomorphism of Brieskorn and of Orlik and Solomon, $e_h\mapsto\dlog f_h$, the
algebra $\OS^\bullet(\cD_n)$ is the algebra of logarithmic forms on the complement
\cite[Theorem~3.5]{EL}.

\begin{proposition}\label{prop:os}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $\Omega_B$ is an integer combination of products
$\dlog f_{h_1}\wedge\cdots\wedge\dlog f_{h_{n-1}}$ of forms of $\cD_n$.
\item The walls $r_i=r_j$ with $i,j$ in one block are the hyperplanes $t_i=t_j$, which
are not in $\cD_n$. The sum of Proposition~\ref{prop:linext} lies in the Orlik--Solomon
algebra of $\cD_n$ together with these walls, and its residue along each wall is $0$.
\item For the cube $B=([n-1])$,
$\Omega_B=(-1)^{n-1}\bigwedge_{i<n}\bigl(\dlog t_i-\dlog(1+t_i)\bigr)$. When $C_B$ is a
simplex with facet forms $\ell_0,\dots,\ell_{n-1}$,
$\Omega_B=\pm\sum_j(-1)^j\bigwedge_{i\ne j}\dlog\ell_i$, with the sign fixed by positivity.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Eur and Lam's canonical form of a tope is an integral element of the reduced
Orlik--Solomon algebra of the oriented matroid \cite[Theorem~2.5]{EL}, and for a real
arrangement it maps to the canonical form of the chamber \cite[Theorem~3.6]{EL}.
(b) is (F2): the residue along a wall vanishes because the two simplices on either
side induce opposite orientations on it. By the residue exact sequence
$0\to\OS(\cA\setminus H)\to\OS(\cA)\to\OS(\cA/H)\to0$ \cite[Proposition~2.2]{EL}, an
element with zero residue along $H$ comes from $\OS(\cA\setminus H)$; removing the walls
one at a time gives a second derivation of (a), without the integrality.
(c) The cube is a product of segments, and $dt/(t(1+t))=\dlog t-\dlog(1+t)$; the sign is
$(-1)^{n-1}$ because $r_i=-t_i$ on the cube. The simplex formula is the image of
$\pm\partial e_{\{0,\dots,n-1\}}$ \cite[Remark~4.5]{EL}.
\end{proof}

For $n=3$, with $x_i=\dlog t_i$, $e_{12}=\dlog(t_1+t_2)$ and $e_{i3}=\dlog(t_i+1)$, the
square is $\Omega_{(\{1,2\})}=(x_1-e_{13})\wedge(x_2-e_{23})$ and the triangle
$(\{1\},\{2\})$ is $-x_1\wedge e_{12}+x_1\wedge e_{23}-e_{12}\wedge e_{23}$.

\begin{remark}\label{rem:EL}
Eur and Lam define the canonical form of a tope by a sum of terms $\pm\partial e_B$ over
a triangulation of the reoriented oriented matroid \cite[Theorem~2.5]{EL}; in the
realizable case this is a triangulation on the side of the polar dual, and every term
is the form of a simplex bounded by hyperplanes of the arrangement, the hyperplane at
infinity included. Proposition~\ref{prop:linext} is the triangulation of the chamber
itself. It uses walls that are not in the arrangement, and they cancel. Both give the
same element, by uniqueness.
\end{remark}

\section{Flats, exponents and facets}\label{sec:flats}

From here on $\Gamma$ is a connected graph on $[n]$ with positive numbers $m_e$ on its
edges, and $\delta S$ is the set of edges with one end in $S$ and one in $S^c$.

\subsection{The reduced algebra}
Let $\OS^\bullet(\cA_\Gamma)$ be the Orlik--Solomon algebra of the central arrangement,
with generators $e_H$ and the derivation $\partial$ with $\partial e_H=1$, and let
$\OSb^\bullet=\ker\partial$ be the reduced algebra \cite[Section~2]{EL}. Put
$\omega_w=\sum_Ha_He_H$ with the exponents \eqref{eq:exp}; it lies in $\OSb^{\,1}$ because
the exponents sum to $0$. For any hyperplane $H_0$ of $\cA_\Gamma$, the map
$e_H\mapsto e_H-e_{H_0}$ identifies $\OSb^\bullet$ with the Orlik--Solomon algebra of the
affine arrangement obtained by putting $H_0$ at infinity, and it sends
$\sum_{H\ne H_0}a_H\dlog f_H$ to $\omega_w$ \cite[Section~5]{EL}, \cite{OTbook}. So the
Aomoto complex $(\OSb^\bullet,\omega_w\wedge)$ and its top cohomology
\[
H^{n-1}(w)=\OSb^{\,n-1}\big/\omega_w\wedge\OSb^{\,n-2}
\]
do not depend on the hyperplane put at infinity; for $x_n$ they are those of the
introduction. The chamber forms $\Omega_P$ are the canonical forms in $\OSb^{\,n-1}$ of the
topes that are bounded with respect to $x_n$ \cite[Theorem~3.6 and Definition~4.1]{EL}.

\subsection{Dense flats}
A flat $X$ of $\cA_\Gamma$ is \emph{dense} if its localization
$\{H\in\cA_\Gamma: H\supseteq X\}$ is indecomposable, that is, if the corresponding flat
of the matroid is connected. Its exponent is $a_X=\sum_{H\supseteq X}a_H$.

\begin{lemma}[dense flats]\label{lem:dense}
The proper dense flats of $\cA_\Gamma$ are of two kinds.
\begin{enumerate}[leftmargin=2em]
\item $X_U=\{x_i=0,\ i\in U\}$ for $U\in\cC$. Its localization is $\cA_{\Gamma[U]}$, in the
coordinates of $U$, and its exponent is $a_{X_U}=\ell_U(w)$.
\item Balanced flats $X_{T_+,T_-}=\{x_i=y\ (i\in T_+),\ x_j=-y\ (j\in T_-)\}$, for disjoint
nonempty $T_\pm$ such that the bipartite graph $\Gamma(T_+,T_-)$ of all edges of $\Gamma$
between $T_+$ and $T_-$ is connected on $T_+\cup T_-$ and is a single edge or
$2$-connected. Its exponent is the positive constant $m(\Gamma(T_+,T_-))$.
\end{enumerate}
The dense flats contained in the hyperplane $x_j=0$ are the $X_U$ with $j\in U\in\cC$.
Those contained in an edge hyperplane $x_i+x_k=0$ are the $X_U$ with
$\{i,k\}\subseteq U\in\cC$ and the balanced flats with $ik\in\Gamma(T_+,T_-)$. In
particular the dense flats at infinity $(x_n=0)$ are the $X_S$ for the facet sets and
the open sets $S$.
\end{lemma}

\begin{proof}
Let $x$ be a general point of a flat $X$ and $U=\{i:x_i=0\}$. The hyperplanes containing
$X$ are the $x_i$ $(i\in U)$, the edges of $\Gamma[U]$, and the edges $ij$ with
$i,j\notin U$ and $x_i+x_j\equiv0$ on $X$. The last form a graph $G$ on $U^c$. If $ij$ and
$jk$ are edges of $G$ then $x_i=x_k\ne-x_k$ on $X$, so each component of $G$ is
bipartite, with parts $T_\pm$ where the coordinates equal $\pm y$, and contains all edges
of $\Gamma$ between its parts. The variables of $U$ and of the components are disjoint,
so the matroid of the localization is the direct sum of that of $\cA_{\Gamma[U]}$ and of
the graphic matroids of the components of $G$ that have an edge. It is connected exactly
when there is one summand and that summand is connected. The matroid of $\cA_{\Gamma[U]}$
is connected if and only if $\Gamma[U]$ is: the circuits $\{x_i,x_j,x_i+x_j\}$ link the
elements along edges, and a disconnected graph gives a direct sum. The graphic matroid
of a connected graph is connected if and only if the graph is a single edge or
$2$-connected \cite[Chapter~4]{Oxley}. The exponents and the containments are read off
directly. The origin $X_{[n]}$ is not proper, and $\ell_{[n]}\equiv0$.
\end{proof}

For the unit round robin the balanced flats are the $X_{T_+,T_-}$ with $|T_+|=|T_-|=1$ or
$|T_+|,|T_-|\ge2$, with exponent $|T_+||T_-|$, and every nonempty proper $U$ is in $\cC$.

\begin{remark}\label{rem:resonant}
Every balanced exponent is a positive constant, for every $w$; already the edge
hyperplanes are dense with exponent $m_e$. For integer $m_e$, the condition that no
connected flat has an integer exponent \cite[(2.1)]{Lam} therefore fails at every score
vector, and so the geometric twisted intersection form, whose definition in
\cite[Section~2.4]{Lam} assumes it, is not available. The statements below use only the
Aomoto complex and identities of rational functions.
\end{remark}

Write $\beta(G)$ for the beta invariant of the matroid of $\cA_G$: the number of bounded
chambers of $\cD_G$ for a connected graph $G$ with at least two vertices, $1$ for a
single vertex, and $0$ for a disconnected $G$. Recall that the beta invariant of a
matroid with at least two elements is nonzero exactly when the matroid is connected
\cite{Crapo}.

\begin{lemma}\label{lem:beta}
For $U\in\cC$ the localization of $\cA_\Gamma$ at $X_U$ is $\cA_{\Gamma[U]}$ and the
simplification of the contraction is $\cA_{\Gamma[U^c]}$. So
\[
\kappa_U:=\beta(\cA_\Gamma|_{X_U})\,\beta(\cA_\Gamma/X_U)=\beta(\Gamma[U])\,\beta(\Gamma[U^c]),
\]
which is nonzero exactly when $\Gamma[U^c]$ is connected. In particular $\kappa_S\ge1$ for
a facet set and $\kappa_S=0$ for an open set. For the round robin,
$\kappa_U=a(|U|-1)\,a(n-|U|-1)$.
\end{lemma}

\begin{proof}
Restricted to $X_U$, a hyperplane $x_j$ or $x_j+x_k$ with $j,k\notin U$ stays as it is,
and an edge from $i\in U$ to $j\notin U$ becomes $x_j=0$, parallel to the coordinate
hyperplane. The beta invariant is $(-1)^{r-1}\chi'(1)$ for the characteristic polynomial
$\chi$, which depends only on the lattice of flats, so parallel elements do not change
it \cite{Crapo}.
\end{proof}

\subsection{The polytope of scores}

\begin{proposition}[facets of the zonotope]\label{prop:facets}
Let $Z=Z_{\Gamma,m}=\sum_{ij\in\Gamma}m_{ij}[e_i,e_j]$, a polytope of dimension $n-1$ in
$\sum w_i=m(\Gamma)$.
\begin{enumerate}[leftmargin=2em]
\item For every $\emptyset\ne S\subsetneq[n]$, $\ell_S\le0$ on $Z$, and the face
$Z\cap H_S$ is
$Z_{\Gamma[S],m}+Z_{\Gamma[S^c],m}+\sum_{e\in\delta S}m_e\,e_{e\cap S^c}$, of dimension
$n-c(\Gamma[S])-c(\Gamma[S^c])$, where $c$ counts connected components.
\item The facets of $Z$ are the faces $Z\cap H_S$ with $\Gamma[S]$ and $\Gamma[S^c]$ both
connected, one for each such $S$. Hence
$Z=\{\sum_iw_i=m(\Gamma),\ \ell_S(w)\le0\ \text{for all such }S\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The face of a Minkowski sum minimising a linear function is the sum of the faces of
the summands minimising it. For the function $\sum_{i\in S}w_i$ the segment of $e=ij$
contributes all of itself if $e$ lies inside $S$ or inside $S^c$, and its end
$m_e\,e_{e\cap S^c}$ if $e\in\delta S$. This gives (1), the dimension being the rank of
the vectors $e_i-e_j$ over the edges inside $S$ or $S^c$. For (2), the face minimising a
general linear function $c$ is spanned by the edges with $c_i=c_j$; it is a facet exactly
when these edges form a graph with two components $S$, $S^c$, and then it is the face
minimising $\sum_{i\in S}w_i$ or $\sum_{i\in S^c}w_i$. Distinct $S$ give distinct facets,
as their indicator vectors are distinct modulo the all-ones vector.
\end{proof}

The inequality description is Postnikov's \cite[Proposition~6.3]{Pos} for a sum of
segments; for faces of zonotopes compare \cite[Chapter~7]{Zie}.

\begin{lemma}\label{lem:distinct}
For $U\ne V$ in $\cC$, the affine functions $\ell_U,\ell_V$ on the space of score vectors
are proportional only if $V=U^c$, and then $\ell_{U^c}=-\ell_U-m(\delta U)$, so
$H_U\cap H_{U^c}=\emptyset$. In particular no $H_V$ with $V\ne U$ contains $H_U$.
\end{lemma}

\begin{proof}
The linear part of $\ell_U$ is minus the indicator vector of $U$; modulo the all-ones
vector, two indicator vectors are proportional only if $V=U$ or $V=U^c$. Then
$\ell_U+\ell_{U^c}=m(\Gamma[U])+m(\Gamma[U^c])-m(\Gamma)=-m(\delta U)<0$, as $\Gamma$ is
connected.
\end{proof}

\section{Where the chamber forms are a basis}\label{sec:basis}

\subsection{Three inputs}

\begin{proposition}[dimension]\label{prop:dim}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $\dim H^{n-1}(w)\ge\beta(\Gamma)$ for every $w$, with equality for $w$ off finitely
many hyperplanes.
\item Let $H$ be a hyperplane of $\cA_\Gamma$ such that $a_X(w)\ne0$ for every dense flat
$X\subseteq H$. Then $H^k(\OSb^\bullet,\omega_w)=0$ for $k<n-1$ and
$\dim H^{n-1}(w)=\beta(\Gamma)$.
\item Let $\cU(w)=\{U\in\cC:\ell_U(w)=0\}$. If some vertex of $\Gamma$, or some edge of
$\Gamma$, lies in no member of $\cU(w)$ (an edge lies in $U$ if both its ends do), then
$\dim H^{n-1}(w)=\beta(\Gamma)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(ii) Put $H$ at infinity. The affine arrangement is real and essential, its Aomoto
complex is $(\OSb^\bullet,\omega_w\wedge)$ by Section~\ref{sec:flats}, and it has
$\beta(\Gamma)$ bounded chambers, since the beta invariant of the matroid does not depend
on the element put at infinity. Bailet and Yoshinaga's theorem
\cite[Theorem~3.1]{BY}, with their Proposition~2.11 identifying their chamber complex
with the Aomoto complex, gives the claim when the exponent is nonzero at every dense
flat contained in the hyperplane at infinity. (iii) By Lemma~\ref{lem:dense}, for
$H=\{x_j=0\}$ the hypothesis of (ii) says that no member of $\cU(w)$ contains $j$; for
$H=\{x_i+x_k=0\}$, that none contains $\{i,k\}$, the balanced exponents being positive.
(i) A general $w$ lies on no $H_U$, so there the rank of $\omega_w\wedge$ on $\OSb^{\,n-2}$
is $\dim\OSb^{\,n-1}-\beta(\Gamma)$ by (iii); this rank is lower semicontinuous in $w$.
\end{proof}

\subsection{The cohomology at every score vector}

\begin{theorem}[nonresonance]\label{thm:nonres}
Let $\Gamma$ be a connected graph with positive numbers $m_e$ on its edges. For every score
vector $w$, $H^k(\OSb^\bullet,\omega_w\wedge)=0$ for $k<n-1$ and $\dim H^{n-1}(w)=\beta(\Gamma)$.
\end{theorem}

The proof has five steps. Put $x_n$ at infinity, so that $\OSb^\bullet$ is the
Orlik--Solomon algebra of $\cD_\Gamma$, realised by the theorem of Brieskorn and of Orlik and
Solomon as the algebra $A^\bullet$ of forms on the complement $M=\C^{n-1}\setminus\cD_\Gamma$
generated by the $\dlog f_H$, $H\ne x_n$; here $\omega_w=\sum_{H\ne x_n}a_H\dlog f_H$
(Section~\ref{sec:flats}). The projective closure of $\cD_\Gamma$ together with the hyperplane
at infinity is the projective arrangement $\overline{\cA}_\Gamma\subset\mathbb P^{n-1}$ of
$\cA_\Gamma$, with $x_n$ at infinity, and $M$ is its complement. Its flats are those of
$\cA_\Gamma$, and the exponent of a flat $X$ is $a_X(w)=\sum_{H\supseteq X}a_H$, the hyperplane
$x_n$ included, with $a_{x_n}=-w_n=-\sum_{H\ne x_n}a_H$.

\emph{Step 1: scaling.} For $\tau\ne0$, multiplication by $\tau^k$ in degree $k$ is an
isomorphism of complexes from $(A^\bullet,\omega_w\wedge)$ to $(A^\bullet,\tau\omega_w\wedge)$,
since $\tau^{k+1}\omega_w\wedge x=\tau\omega_w\wedge\tau^kx$. So the two complexes have the same
cohomology. Fix $\tau>0$ with $\tau|a_X(w)|<1$ for every flat $X$; there are finitely many.

\emph{Step 2: the comparison.} Let $\mathcal L_\tau$ be the rank-one local system of flat
sections of $d+\tau\omega_w$ on the trivial line bundle on $M$, with local sections the multiples
of $\prod_Hf_H^{-\tau a_H}$ and monodromy $\exp(\pm2\pi i\,\tau a_H)$ around $H$, the hyperplane at
infinity included (the sign depends on the orientation convention). By
\cite[Theorem~4.1, Corollary~4.2]{STV}, for an affine arrangement with residues $P_H$ and
$P_\infty=-\sum_HP_H$ at infinity, $H^p(M,\mathcal L_\tau)$ is the cohomology of the span of the
products of the $\dlog f_H$ with the differential $\tau\omega_w\wedge$, our complex, as soon as no
sum $P_X=\sum_{H\supseteq X}P_H$ over a dense edge $X$ of the projective arrangement is a positive
integer. Here $P_X=\tau a_X(w)$ has $|P_X|<1$, so it is not a positive integer; the value $0$
is allowed. So
$H^p(M,\mathcal L_\tau)\cong H^p(\OSb^\bullet,\omega_w\wedge)$ for all $p$.

\emph{Step 3: the resonant flats.} In \cite[Section~2.1]{Xie} a flat is irreducible if it is
not the union of two proper subsets whose ranks add up to its rank, and resonant if moreover its
rank is at most $n-1$ (a nonempty intersection in $\mathbb P^{n-1}$, a proper flat) and the
product of the monodromies of its hyperplanes is $1$. Two such subsets meet in a set of rank $0$,
by submodularity, hence are disjoint; so the irreducible flats are our dense flats. The product
of the monodromies over $X$ is
$\exp(\pm2\pi i\,\tau a_X(w))$, which is $1$ exactly when $a_X(w)=0$, since $|\tau a_X(w)|<1$. By
Lemma~\ref{lem:dense} the balanced flats have positive exponents, so the resonant flats are the
$X_U$ with $U\in\cC$ and $\ell_U(w)=0$, single coordinate hyperplanes $x_i$ with $w_i=0$
included.

\emph{Step 4: the certificate.} Xie's Theorem~1.4 \cite{Xie} states that $H^p(M,\mathcal L)=0$ for
all $p\ne n-1$ if no nonzero map $\lambda$ from the resonant flats to the nonnegative integers
makes $H\mapsto\sum_{F\ni H}\lambda(F)$ constant on the hyperplanes of the arrangement, here all
hyperplanes of $\cA_\Gamma$, $x_n$ included. Define a weight $\nu$ on them by $\nu(x_i)=\deg_\Gamma(i)$ and $\nu(x_i+x_j)=-2$ for
$ij\in\Gamma$. Then $\sum_H\nu(H)=2|E(\Gamma)|-2|E(\Gamma)|=0$, and for $U\in\cC$
\[
\sum_{H\supseteq X_U}\nu(H)=\sum_{i\in U}\deg_\Gamma(i)-2|E(\Gamma[U])|=|\delta U|>0 ,
\]
the number of edges leaving $U$, which is positive because $\Gamma$ is connected and
$\emptyset\ne U\ne[n]$. If $\lambda$ were a nonzero map with
$\sum_{F\ni H}\lambda(F)=c$ for every $H$, then
\[
0=c\sum_H\nu(H)=\sum_H\nu(H)\sum_{F\ni H}\lambda(F)=\sum_F\lambda(F)\sum_{H\in F}\nu(H)
=\sum_F\lambda(F)\,|\delta U_F|>0 ,
\]
with $F=X_{U_F}$, a contradiction. So Xie's theorem applies, and $H^p(M,\mathcal L_\tau)=0$ for
$p\ne n-1$. (When no flat is resonant the hypothesis holds trivially. Xie's own proof of his
Theorem~1.4 starts by producing a weight of exactly this kind, with sum zero and positive on
every resonant flat \cite[Section~3.2]{Xie}; here it is explicit.)

\emph{Step 5: the count.} By Steps 1 to 4, $H^k(\OSb^\bullet,\omega_w\wedge)=0$ for $k<n-1$. The
alternating sum of the dimensions of the cohomology of a finite complex equals that of its
terms, which does not depend on $w$; at a general $w$ it is $(-1)^{n-1}\beta(\Gamma)$ by
Proposition~\ref{prop:dim}(ii). So $\dim H^{n-1}(w)=\beta(\Gamma)$. This proves
Theorem~\ref{thm:nonres}.

\begin{remark}\label{rem:nonres}
Positivity of the $m_e$ enters only through the balanced flats, whose exponents must not
vanish; the weight $\nu$ is negative on every balanced flat, so it would not certify a
vanishing balanced exponent. The weight does not work for every arrangement: for the braid
arrangement of rank three, six lines in the plane, with exponents $u$ on two opposite lines,
$v$ and $w$ on the other two pairs and $u+v+w=0$, the four triple points have exponent $0$,
the map that is $1$ on each of them covers every line twice, and the first cohomology of the
Aomoto complex is not zero (Section~\ref{sec:comp}).
\end{remark}

Let $\cF$ denote the set of score vectors at which the chamber forms are not a basis of
$H^{n-1}(w)$. Stack the chamber forms with the elements $\omega_w\wedge y$, for $y$ in a
basis of $\OSb^{\,n-2}$, in coordinates of $\OSb^{\,n-1}$; call this the stacked matrix.

\begin{lemma}\label{lem:closed}
The chamber forms are a basis of $H^{n-1}(w)$ if and only if the stacked matrix has rank
$\dim\OSb^{\,n-1}$. So $\cF$ is Zariski closed, and a basis at $w$ forces
$\dim H^{n-1}(w)=\beta(\Gamma)$.
\end{lemma}

\begin{proof}
Full rank means that the forms span $H^{n-1}(w)$. Since $\dim H^{n-1}(w)\ge\beta(\Gamma)$
by Proposition~\ref{prop:dim}(i), $\beta(\Gamma)$ spanning elements are a basis, and then
the dimension is $\beta(\Gamma)$. Rank below $\dim\OSb^{\,n-1}$ is the vanishing of all
maximal minors.
\end{proof}

\subsection{Lam's form and the Gram matrix}
The third input is Lam's bilinear form \cite{Lam} on $\OSb^{\,n-1}$, with the element
$x_n$ distinguished. For $x,y\in\OSb^{\,n-1}$,
\[
\langle x,y\rangle^{\dR}=\sum_{F_\bullet}\frac{\Res_{F_\bullet}x\,\Res_{F_\bullet}y}{\prod_{i<n}a_{F_i}}
\]
over the complete flags of flats \cite[Definition~5.6]{Lam}; for a tope $Q$ the residue
$\Res_{F_\bullet}\Omega_Q$ is $0$ or $\pm1$, and nonzero exactly on the flags of faces of
$Q$ \cite[Lemmas~5.13, 5.19, Theorem~5.21]{Lam}, statements about the top degree of the
Orlik--Solomon algebra that pass to $\OSb^{\,n-1}$ by \cite[Corollary~5.12]{Lam}. We use four further statements, as identities
of rational functions of the exponents on $\sum_Ha_H=0$ (see the end of the
introduction):
\begin{enumerate}[label=\textup{(L\arabic*)},leftmargin=3em]
\item the form vanishes on $\omega_a\wedge\OSb^{\,n-2}$ in either argument
\cite[Theorem~7.7 and the paragraph after Example~7.8]{Lam};
\item there are $\beta(\Gamma)$ flags $F_\bullet(b)$, indexed by the $\beta$nbc bases $b$ of
the matroid, and elements $S(F_\bullet(b))\in\OSb^{\,n-1}$ with
$\langle S(F_\bullet(b)),\Omega_Q\rangle^{\dR}=\Res_{F_\bullet(b)}\Omega_Q$ for the bounded
topes $Q$ \cite[Lemma~7.13]{Lam}, and the square matrix of these residues over the bounded topes
$Q$ has determinant $\pm1$ \cite[Proposition~7.12]{Lam};
\item the Gram matrix $G(a)=(\langle\Omega_P,\Omega_Q\rangle^{\dR})$ over the bounded topes
has determinant
$\pm\prod_{F\ni x_n}a_F^{\beta(F)\beta(M_F)}\big/\prod_{F\not\ni x_n}a_F^{\beta(F)\beta(M_F)}$
over the proper flats, where $\beta(F)$ and $\beta(M_F)$ are the beta invariants of the
localization and the contraction \cite[Theorem~7.18]{Lam};
\item the values of the form lie in $\Z[a][a_F^{-1}:F\text{ connected}]$
\cite[Corollary~10.25]{Lam}.
\end{enumerate}
The source states (L4) for the form on the whole top degree of the Orlik--Solomon algebra
and derives it from a formula for pairs of canonical forms of topes
\cite[Theorem~10.24]{Lam}; it holds for all elements because those canonical forms span
the top degree over $\Z$ \cite[Theorem~4.8(2)]{Lam}, and it passes to $\OSb^{\,n-1}$
through the isomorphism $\partial$, which preserves the form \cite[Corollary~5.12]{Lam}.

\begin{lemma}[faces of bounded chambers]\label{lem:faces}
Let $p$ be a point of the closure of a bounded chamber of $\cD_\Gamma$, and let $T$ be the set
of $i<n$ with $p_i=0$. Then $\Gamma[T^c]$ is connected. In particular, if $T\in\cC$ and a face
of the closure of a bounded chamber spans the slice of the flat $X_T$, then $\Gamma[T^c]$ is
connected.
\end{lemma}

\begin{proof}
Let $Q$ be the chamber, and suppose that $\Gamma[T^c]$ has a component $K$ with $n\notin K$. For
$\lambda>0$ let $p_\lambda$ be $p$ with the coordinates $p_i$, $i\in K$, multiplied by
$\lambda$. No form of $\cD_\Gamma$ changes sign between $p$ and $p_\lambda$: the forms $t_i$ and
$t_i+t_j$ with $i,j\in K$ are multiplied by $\lambda$; for an edge $ij$ with $i\in K$ and
$j\in T$ the form $t_i+t_j=t_i$ is multiplied by $\lambda$; there is no edge from $K$ to
$T^c\setminus K$; and the other forms do not change. So $p_\lambda$ lies in the cell of the
arrangement that contains $p$, which lies in the closure of $Q$. Since $p_i\ne0$ for $i\in K$,
the points $p_\lambda$ are unbounded as $\lambda\to\infty$, a contradiction. For the second
statement, the relative interior of a face of the closure of $Q$ is a cell of the arrangement,
and the forms that vanish on a cell are those that vanish on its span. If the face spans the
slice of $X_T$, a point $p$ of its relative interior therefore has $p_i=0$ exactly for
$i\in T$.
\end{proof}

\begin{lemma}[regularity and the determinant]\label{lem:gram}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For a bounded chamber $Q$ and every $x\in\OSb^{\,n-1}$, the rational function
$\langle x,\Omega_Q\rangle^{\dR}$ of the exponents has a reduced denominator that is a
product, without repeated factors, of $a_F$ over connected flats $F$ spanned by faces of the
closure of $Q$. At the exponents \eqref{eq:exp} these are the $\ell_T$ for pole sets $T$ with
$\Gamma[T^c]$ connected, and positive constants. So the function is regular at $a(w)$
whenever $\ell_T(w)\ne0$ for every such $T$, and so is $G$.
\item As a function of $w$,
\[
\det G(a(w))=\pm\,c_{\Gamma,m}\prod_{S\ \mathrm{facet\ set}}\ell_S(w)^{\kappa_S}\Big/\prod_{T}\ell_T(w)^{\kappa_T},
\]
the denominator over the pole sets $T$ with $\Gamma[T^c]$ connected, $\kappa$ as in
Lemma~\ref{lem:beta}, and $c_{\Gamma,m}=\prod_Xa_X^{-\beta(\cA_\Gamma|_X)\beta(\cA_\Gamma/X)}$
over the balanced flats $X$, a positive constant. Open sets do not occur.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $x$ in a basis of $\OSb^{\,n-1}$. Term by term the flag sum has the denominators
$\prod_ia_{F_i}$ for the flags $F_\bullet$ with $\Res_{F_\bullet}\Omega_Q\ne0$, which are flags
of flats spanned by faces of the closure of $Q$, each flat occurring once in a flag. By (L4)
its denominators are products of the $a_F$ with $F$ connected. On
$\sum_Ha_H=0$ the linear forms $a_F$ of distinct proper flats are not proportional. Indeed
that would need two complementary proper flats, and $\cA_\Gamma$ has none: a flat containing
two of $x_i$, $x_j$, $x_i+x_j$ $(ij\in\Gamma)$ contains the third, so each such triple lies
in one flat of the pair, and for a connected graph the triples overlap and cover all
hyperplanes. The functions on $\sum_Ha_H=0$ form a polynomial ring, in which the $a_F$ are
pairwise non-associate primes. So the reduced denominator, taken in general exponents before
specialising, divides the product of the $a_F$ over the flats spanned by faces, each once, and
a product of powers of connected $a_F$; it is therefore a product of distinct $a_F$ for
connected flats $F$ spanned by faces of the closure of $Q$. These flats do not contain $x_n$,
since $Q$ is bounded, and Lemma~\ref{lem:dense} lists them: the balanced flats, with positive
constant exponents, and the $X_T$ with $T\in\cC$, $n\notin T$, for which $\Gamma[T^c]$ is
connected by Lemma~\ref{lem:faces}. (ii) Insert
Lemmas~\ref{lem:dense} and~\ref{lem:beta} in (L3); a decomposable flat has
$\beta(F)=0$.
\end{proof}

\begin{remark}\label{rem:decomp}
The appeal to (L4) is needed: decomposable flats do occur in the face lattices, and
their exponents can vanish on a facet hyperplane. For the unit round robin on five items and
$B=(\{1\},\{4\},\{2,3\})$, the vertex $t=(0,-1,-1,1)$ of $C_B$ is the flat
$X_{\{1\}}\cap X_{\{2,3\},\{4,5\}}$, with exponent $4-w_1=-\ell_{\{2,3,4,5\}}(w)$.
\end{remark}

\subsection{Failure on a facet hyperplane}

\begin{proof}[Proof of Theorem~\ref{thm:graphs}(a)]
Let $S$ be a facet set and $w^0$ a general point of $H_S$; by Lemma~\ref{lem:distinct} it
lies on no other $H_U$, $U\in\cC$. By Lemma~\ref{lem:gram}(i) the functions
$\langle x,\Omega_Q\rangle^{\dR}$ are regular at $a^0=a(w^0)$, so
$x\mapsto(\langle x,\Omega_Q\rangle^{\dR}(a^0))_Q$ is a linear map on $\OSb^{\,n-1}$. It
vanishes on $\omega_{w^0}\wedge\OSb^{\,n-2}$: since $\sum_Ha_H=0$ we have
$\omega_a=\sum_{H\ne x_n}a_H(e_H-e_{x_n})$, the function
$\langle\omega_a\wedge y,\Omega_Q\rangle^{\dR}=\sum_{H\ne x_n}a_H\langle(e_H-e_{x_n})\wedge
y,\Omega_Q\rangle^{\dR}$ vanishes identically by (L1), and each term is regular at $a^0$,
because $(e_H-e_{x_n})\wedge y$ lies in $\OSb^{\,n-1}$. If the $\Omega_P$ were a basis at $w^0$, then each
$S(F_\bullet(b))$ would be $\sum_Pc_{bP}\Omega_P$ modulo $\omega_{w^0}\wedge\OSb^{\,n-2}$,
and pairing with the $\Omega_Q$ would express the residue matrix of (L2), of determinant
$\pm1$, as $(c_{bP})\,G(a^0)$. But $\det G(a^0)=0$ by Lemma~\ref{lem:gram}(ii), since
$\kappa_S\ge1$ and the denominator does not vanish at $w^0$. So $w^0\in\cF$, and $\cF$ is
closed by Lemma~\ref{lem:closed}; hence $H_S\subseteq\cF$. The statement on the span is
Theorem~\ref{thm:rank} below.
\end{proof}

\subsection{The rank on a facet hyperplane}

\begin{theorem}\label{thm:rank}
Let $S$ be a facet set and $\kappa_S=\beta(\Gamma[S])\,\beta(\Gamma[S^c])$. There is a dense
Zariski open subset $H_S^\circ$ of $H_S$ such that at every $w\in H_S^\circ$ the space
$H^{n-1}(w)$ has dimension $\beta(\Gamma)$ and the classes of the chamber forms span a subspace
of dimension $\beta(\Gamma)-\kappa_S$.
\end{theorem}

\begin{corollary}\label{cor:rankrr}
For the round robin and $n\in S\subsetneq[n]$, at a general point of $H_S$ the chamber forms
span a subspace of $H^{n-1}(w)$ of dimension $a(n-1)-a(|S|-1)\,a(n-|S|-1)$.
\end{corollary}

Here and below, a statement holds at a general point of $H_S$ if it holds on a dense Zariski open
subset of $H_S$. The corollary is Theorem~\ref{thm:rank} with Lemma~\ref{lem:beta}; for
$n=3,4$ it is the table in Section~\ref{sec:roundrobin}. Since $\kappa_S\ge1$,
Theorem~\ref{thm:rank} gives Theorem~\ref{thm:graphs}(a) again at the points of $H_S^\circ$.

The proof uses the elements $S_b=S(F_\bullet(b))$ of (L2). By their definition
\cite[Section~7.5]{Lam}, $S_b=\bar\omega(F_{n-1})\wedge\cdots\wedge\bar\omega(F_1)$ with
$\bar\omega(F)=\sum_{H\in F}a_H(e_H-e_{x_n})$ for the flats $F_i$ of the flag $F_\bullet(b)$; so
$S_b$ has coefficients that are polynomials in the exponents. Let $Z=(\Res_{F_\bullet(b)}\Omega_Q)$
be the matrix of (L2) and $D=(\langle S_b,S_c\rangle^{\dR})_{b,c}$.

\begin{lemma}\label{lem:D}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item As rational functions of the exponents on $\sum_Ha_H=0$, $G^{-1}=Z^{-1}DZ^{-T}$.
\item Each entry of $D$ has a reduced denominator that is a product of distinct $a_F$ over
connected flats $F$.
\item At the exponents \eqref{eq:exp}, the entries of $G(a(w))^{-1}$ have at most a simple pole
along $H_S$, for every facet set $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For generic exponents the chamber forms are a basis of $\OSb^{\,n-1}$ modulo
$\omega_a\wedge\OSb^{\,n-2}$ \cite[Theorem~7.6]{Lam}, and $G$ is invertible by (L3). Write
$S_b\equiv\sum_PM_{bP}\Omega_P$ modulo $\omega_a\wedge\OSb^{\,n-2}$. By (L1) and (L2),
$Z=MG$ and $D=MGM^T$, so $D=ZG^{-1}Z^T$ for generic exponents, hence identically; and $Z$ is
a constant matrix of determinant $\pm1$.
(ii) Denominators without repeated factors come from the flag sum itself: the coefficients of
the $S_b$ are polynomials, each flag contributes the product of the $a_F$ of its flats, each
flat once, and the $a_F$ of distinct proper flats are pairwise non-associate primes of the
polynomial ring of functions on $\sum_Ha_H=0$ (proof of Lemma~\ref{lem:gram}). So the reduced
denominator divides $\prod_Fa_F$ over all proper flats. Only connected flats occur: by
(i), $D=Z\operatorname{adj}(G)Z^T/\det G$; the entries of $\operatorname{adj}G$ are
polynomials in entries of $G$, whose denominators are products of connected $a_F$ by
Lemma~\ref{lem:gram}(i), and $\det G$ is a product of powers of connected $a_F$ by (L3), the
beta invariant of a decomposable flat being $0$. (Alternatively, (L4) applies to the $S_b$
directly, since it holds for all elements.) By unique factorisation the reduced denominator
divides $\prod a_F$ over the connected flats.
(iii) By Lemma~\ref{lem:dense}, at the exponents \eqref{eq:exp} the connected flats have the
exponents $\ell_U(w)$, $U\in\cC$, and positive constants; by Lemma~\ref{lem:distinct} only
$U=S$ gives a function vanishing on $H_S$, and it occurs at most once. None of these
functions vanishes identically, so the identity (i) specialises to $a(w)$, where $\det G$ is
not identically zero by Lemma~\ref{lem:gram}(ii). So the entries of $G(a(w))^{-1}$ have at
most the factor $\ell_S$ in the denominator, to the first power. The order matters: a single
flag term can contain a decomposable flat whose exponent is a multiple of $\ell_S$
(Remark~\ref{rem:decomp}); such terms cancel before specialising, by (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Let $\mathcal O$ be the local ring of the space of score vectors at the generic point of $H_S$:
the rational functions of $w$ whose denominator does not vanish identically on $H_S$. It is a
discrete valuation ring with parameter $\ell_S$. By Lemma~\ref{lem:gram}(i) the entries of
$G=G(a(w))$ lie in $\mathcal O$: their denominators are products of $\ell_T$ for pole sets $T$
and of positive constants, and no $\ell_T$ vanishes identically on $H_S$, since $T\ne S$ and
$\ell_{S^c}=-\ell_S-m(\delta S)$ (Lemma~\ref{lem:distinct}). By Lemma~\ref{lem:gram}(ii) and
Lemma~\ref{lem:distinct}, $\det G$ is $\ell_S^{\kappa_S}$ times a unit of $\mathcal O$. Over the
principal ideal domain $\mathcal O$ write $G=U\operatorname{diag}(\ell_S^{e_1},\dots,
\ell_S^{e_\beta})V$ with $U,V$ invertible over $\mathcal O$ and $e_i\ge0$. Then
$G^{-1}=V^{-1}\operatorname{diag}(\ell_S^{-e_i})U^{-1}$ has a pole of order $\max_ie_i$ along
$H_S$, so every $e_i\le1$ by Lemma~\ref{lem:D}(iii), while $\sum_ie_i=\kappa_S$. So exactly
$\kappa_S$ of the $e_i$ equal $1$, and the reduction of $G$ modulo $\ell_S$, which is its
restriction to $H_S$, has rank $\beta-\kappa_S$ over the field of rational functions on $H_S$:
some minor of size $\beta-\kappa_S$ restricts to a nonzero function on $H_S$, and every larger
minor vanishes on $H_S$ where $G$ is regular.

Let $H_S^\circ$ be the set of $w\in H_S$ that lie on no other $H_U$, $U\in\cC$, and at which that
minor is regular and nonzero; it is dense and open in $H_S$. Let $w\in H_S^\circ$. The only
member of $\cU(w)$ is $S$, so a vertex of $S^c$ lies in no member and
$\dim H^{n-1}(w)=\beta(\Gamma)$ by Proposition~\ref{prop:dim}(iii). As in the proof of
Theorem~\ref{thm:graphs}(a), $\Phi(x)=(\langle x,\Omega_Q\rangle^{\dR}(a(w)))_Q$ is a linear
map $H^{n-1}(w)\to\C^\beta$. It is onto: writing $S_b$ in a basis $(y_k)$ of $\OSb^{\,n-1}$ with
polynomial coefficients $c_{bk}$, the identity
$\sum_kc_{bk}(a)\langle y_k,\Omega_Q\rangle^{\dR}=Z_{bQ}$ of (L2) specialises to $a(w)$, where
every term is regular, and says that $\Phi$ maps the elements $S_b(a(w))$ to the rows of $Z$.
So $\Phi$ is an isomorphism. It maps the class of $\Omega_P$ to the row of $G(a(w))$ indexed by
$P$, so the classes of the chamber forms span a space of dimension
$\operatorname{rank}G(a(w))=\beta-\kappa_S$.
\end{proof}

By Theorem~\ref{thm:nonres}, $H^{n-1}(w)$ has dimension $\beta(\Gamma)$ at every point of
$H_S$, not only on $H_S^\circ$; the proof above does not need this.

\subsection{The criterion}\label{sec:criterion}
We now finish the proof of Theorem~\ref{thm:graphs}. The sufficient condition comes from Bailet and
Yoshinaga; the open sets are handled by the Gram matrix; and the criterion follows.

\begin{proposition}\label{prop:if}
If $\ell_S(w)\ne0$ for every $S\in\cC$ with $n\in S$, that is, for every facet set and
every open set, then the chamber forms are a basis of $H^{n-1}(w)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:dense} the dense flats at infinity are the $X_S$ with $n\in S\in\cC$,
with exponents $\ell_S(w)$. Bailet and Yoshinaga \cite[Theorem~3.1]{BY} show, for a real
arrangement whose exponents are nonzero at every dense flat at infinity, that the top
cohomology of their chamber complex is the free module on the bounded chambers, the
other degrees vanishing; their proof gives that the natural map from the span of the
bounded chambers is an isomorphism. Their Proposition~2.11 identifies the chamber complex
with the Aomoto complex, a chamber of top degree going to the corresponding element of
Yoshinaga's chamber basis \cite{Yos}, and Eur and Lam \cite[Corollary~4.10]{EL}
identify that basis with the canonical forms of the chambers, up to a power of $2\pi i$
(they take topes bounded with respect to a general extension $q$, chosen as a perturbation
of the hyperplane at infinity, so that the bounded chambers are among them
\cite[Section~5]{EL}).
\end{proof}

\begin{proposition}[general points of the open hyperplanes]\label{prop:generic}
For every open set $S$ the chamber forms are a basis at every point of $H_S$ outside the
hyperplanes $H_U$, $U\in\cC\setminus\{S\}$.
\end{proposition}

\begin{proof}
Let $w\in H_S$ lie on no other $H_U$. Then $\cU(w)=\{S\}$, and a vertex outside $S$ lies
in no member, so $\dim H^{n-1}(w)=\beta(\Gamma)$ by Proposition~\ref{prop:dim}. By
Lemma~\ref{lem:gram} the Gram matrix is regular at $a(w)$ and $\det G(a(w))\ne0$: the
factor $\ell_S$ has exponent $\kappa_S=0$, and no other factor vanishes. As in the proof
of Theorem~\ref{thm:graphs}(a), the map $x\mapsto(\langle x,\Omega_Q\rangle^{\dR}(a(w)))_Q$
is defined on $H^{n-1}(w)$, and on the span of the chamber forms it is given by the
nonsingular matrix $G$. So the forms are independent in $H^{n-1}(w)$, a space of
dimension $\beta(\Gamma)$.
\end{proof}

\begin{example}[a star with its centre normalised]\label{ex:star}
Let $\Gamma$ be the star with centre $4$ and leaves $1,2,3$, every $m_e=1$. Then
$\cD_\Gamma$ is the product of three copies of $\{0,-1\}\subset\C$, $\beta=1$, and the
Aomoto complex is the tensor product of three complexes with
$\omega_i=-w_i\dlog t_i+\dlog(1+t_i)$. Each $H^1=\OS^1/\C\omega_i$ is one-dimensional, and
the form $\dlog t_i-\dlog(1+t_i)$ of the segment spans it unless $w_i=1$. So the chamber
form is a basis exactly off $w_1=1$, $w_2=1$, $w_3=1$. These are the hyperplanes of the
facet sets $\{4,j,k\}$. The open sets $\{4\}$ and $\{4,i\}$ give the hyperplanes $w_4=0$
and $w_i+w_4=1$, on which the hypothesis of Proposition~\ref{prop:if} fails but the
chamber form remains a basis away from the facet hyperplanes; the point $(1,1,1,0)$, for
instance, lies on $w_4=0$ and on all three hyperplanes $w_i=1$. So the sufficient condition of Proposition~\ref{prop:if} is
not necessary for graphs.
\end{example}

\begin{proposition}[the criterion]\label{prop:crit}
For every score vector $w$, the chamber forms are a basis of $H^{n-1}(w)$ if and only if
$\dim H^{n-1}(w)=\beta(\Gamma)$ and $\ell_S(w)\ne0$ for every facet set $S$.
\end{proposition}

This does not use Theorem~\ref{thm:nonres}.

\begin{proof}
``Only if'' is Lemma~\ref{lem:closed} and Theorem~\ref{thm:graphs}(a). For ``if'', let $W_0$ be the set of $w$ with
$\dim H^{n-1}(w)=\beta(\Gamma)$; by Proposition~\ref{prop:dim}(i) it is the set where
$\omega_w\wedge$ has its maximal rank $\rho=\dim\OSb^{\,n-1}-\beta(\Gamma)$, a nonempty
Zariski open subset of the space of score vectors. Let $w_0\in W_0$ and choose
$y_1,\dots,y_\rho\in\OSb^{\,n-2}$ with the $\omega_{w_0}\wedge y_i$ independent. On a Zariski
open neighbourhood $N\subseteq W_0$ of $w_0$ they stay independent, so they span the
image of $\omega_w\wedge$. On $N$ the forms are a basis exactly where the square matrix of
the chamber forms and the $\omega_w\wedge y_i$, in a fixed basis of $\OSb^{\,n-1}$, is
invertible. Its determinant is a polynomial in $w$ that is not identically zero, because
the forms are a basis on a nonempty Zariski open set by Proposition~\ref{prop:if}. So
every irreducible component of $\cF\cap N$ is a hypersurface of $N$, and its closure $Y$
is an irreducible hypersurface contained in the closed set $\cF$. By
Proposition~\ref{prop:if}, $\cF\subseteq\bigcup_{S\in\cC,\,n\in S}H_S$, so $Y=H_S$ for one
such $S$. By Proposition~\ref{prop:generic}, $S$ is not an open set. So $Y$ is the
hyperplane of a facet set, and $\cF\cap W_0$ lies in the union of these.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:graphs}(b),(c)]
(b) is Theorem~\ref{thm:nonres}, and (c) is Proposition~\ref{prop:crit} with (b).
\end{proof}

\begin{remark}\label{rem:general}
The argument for Proposition~\ref{prop:crit} applies to any real arrangement whose exponents on
distinct dense flats at infinity are not proportional, given the analogue of
Proposition~\ref{prop:generic}; we have not written it out in that generality.
\end{remark}

Without Theorem~\ref{thm:nonres}, Propositions~\ref{prop:dim} and~\ref{prop:crit} decide
Theorem~\ref{thm:graphs}(c) outside a small set.

\begin{corollary}\label{cor:Bprime}
The equivalence of Theorem~\ref{thm:graphs}(c) follows from Propositions~\ref{prop:dim}
and~\ref{prop:crit} alone at every $w$ outside
\begin{align*}
B'(\Gamma)=\bigl\{w:\ &\ell_S(w)\ne0\text{ for every facet set }S,\\
&\text{and }\cU(w)\text{ covers every vertex and every edge of }\Gamma\bigr\}.
\end{align*}
The set $B'(\Gamma)$ lies in a finite union of affine subspaces of codimension at least
two, each cut out by an open set and further sets of $\cC$. It is empty if some neighbour of
$n$ lies in no open set; in particular if there are no open sets.
\end{corollary}

\begin{proof}
The first statement is Propositions~\ref{prop:dim}(iii) and~\ref{prop:crit}. At a point of $B'$ the vertex $n$ is
covered by some $U\in\cU(w)$, which is a facet set or an open set, and not a facet set.
Some vertex outside $U$ must be covered by a second member $V$, and $H_U\cap H_V$ has
codimension at least two by Lemma~\ref{lem:distinct}. An edge $nk$ can only be covered by
a member containing $n$ and $k$, which must be an open set.
\end{proof}

\subsection{The round robin}\label{sec:roundrobin}

\begin{proof}[Proof of Theorem~\ref{thm:basis}]
In a complete graph every nonempty proper subset induces a connected graph, so the facet
sets are all the $S$ with $n\in S\subsetneq[n]$ and there are no open sets. The ``if''
direction is Proposition~\ref{prop:if}, and the ``only if'' direction is
Theorem~\ref{thm:graphs}(a); both hold for any positive weights. For the unit round robin and
$T=S^c$, $\ell_S(w)=\binom{|S|}2-\binom n2+\sum_{i\in T}w_i$.
\end{proof}

\begin{corollary}\label{cor:regions}
For the unit round robin the chamber forms are a basis of $H^{n-1}(w)$ for every real $w$ with
$w_i<0$ for all $i<n$, for every real $w$ with $w_i>n-1$ for all $i<n$, and for every $w$
in the relative interior of $\Pi_n$.
\end{corollary}

\begin{proof}
For $n\in S\subsetneq[n]$, $\ell_S(w)=\binom{|S|}2-\binom n2+\sum_{i\notin S}w_i$. If all
$w_i<0$ $(i<n)$ this is negative. If all $w_i>n-1$ it exceeds
$\binom{|S|}2-\binom n2+(n-|S|)(n-1)=\binom{n-|S|}2\ge0$. In the interior of $\Pi_n$,
$\sum_{i\in S}w_i>\binom{|S|}2$ for every proper $S$.
\end{proof}

\begin{remark}\label{rem:halves}
On the hyperplanes $H_T$ with $T\subseteq[n-1]$ a dense flat that is not at infinity
has exponent zero, and the classical sufficient condition, nonresonance at all dense
flats (Yuzvinsky, as quoted in \cite[Theorem~1.2]{BY}), fails. By Theorem~\ref{thm:basis} the
basis survives there, off the hyperplanes of the theorem. The inversion $\theta\mapsto\theta^{-1}$ acts on score vectors by
$w\mapsto\deg_m-w$, with $\deg_m(i)=\sum_{k\ne i}m_{ik}$, which is $(n-1)\mathbf 1-w$ for the unit
round robin, and exchanges $H_S$ with $H_{S^c}$, so it exchanges the two
halves.
\end{remark}

For the unit round robin with $n=3$ and $n=4$ the theorem can be checked directly from the
stacked matrix. For $n=3$ $(\dim\OS^2=7$, $\dim\OS^1=5)$ the greatest common divisor of the maximal minors of
the reduced matrix is $(w_1-2)(w_2-2)(w_1+w_2-3)$, the product of the equations of
$H_{\{2,3\}}$, $H_{\{1,3\}}$ and $H_{\{3\}}$, and the cofactors generate the unit ideal; so
the forms fail exactly on these three lines. For $n=4$ $(\dim\OS^3=35$, $\dim\OS^2=30)$
the rank deficiency of the stacked matrix over the function field of each hyperplane is as
follows; it is the drop of Corollary~\ref{cor:rankrr}.
\begin{center}\small
\begin{tabular}{lcc}
\toprule
hyperplane & rank deficiency & $a(|S|-1)\,a(n-|S|-1)$\\
\midrule
$H_{\{4\}}$, $H_{\{i,j,4\}}$ & 3 & 3\\
$H_{\{i,4\}}$ & 1 & 1\\
$H_T$, $T\subseteq[3]$ (all seven) & 0 & --\\
\bottomrule
\end{tabular}
\end{center}
In both cases the rank of $\omega_w\wedge$ itself does not drop on any $H_S$: the cohomology
keeps dimension $a(n-1)$, and the failure is that a combination of chamber forms becomes
exact.

\subsection{The rank on the pole side}
The hyperplanes $H_T$ of the pole sets $T$ with $\Gamma[T^c]$ connected carry the poles of
$G$ (Lemma~\ref{lem:gram}). There the coefficient of the pole has the rank complementary to
that of Theorem~\ref{thm:rank}.

\begin{theorem}\label{thm:polerank}
Let $T$ be a pole set with $\Gamma[T^c]$ connected, and
$\kappa_T=\beta(\Gamma[T])\,\beta(\Gamma[T^c])$. Along $H_T$ the entries of $G=G(a(w))$ have at
most simple poles and those of $G^{-1}$ have none. At a general point of $H_T$ the matrix
$(\ell_TG)|_{H_T}$ of the coefficients of the poles has rank $\kappa_T$, and $G^{-1}|_{H_T}$ has
rank $\beta(\Gamma)-\kappa_T$.
\end{theorem}

\begin{proof}
Let $\mathcal O$ be the local ring of the space of score vectors at the generic point of $H_T$,
a discrete valuation ring with parameter $\ell_T$, and $k$ its residue field, the field of
rational functions on $H_T$. By Lemma~\ref{lem:distinct} a general point $w^0$ of $H_T$ lies on
no other $H_U$, $U\in\cC$; in particular $\ell_S(w^0)\ne0$ for every $S\in\cC$ with $n\in S$,
including $S=T^c$, for which $\ell_{T^c}=-\ell_T-m(\delta T)$. So the chamber forms are a basis
of $H^{n-1}(w^0)$ by Proposition~\ref{prop:if}, without Theorem~\ref{thm:nonres}.

The matrix $M$. Consider the $\mathcal O$-linear map
$\varphi:\mathcal O^\beta\oplus(\OSb^{\,n-2}\otimes\mathcal O)\to\OSb^{\,n-1}\otimes\mathcal O$,
$(c,y)\mapsto\sum_Pc_P\Omega_P+\omega_{a(w)}\wedge y$, whose matrix has polynomial entries. At
$w^0$ it is onto, since the chamber forms span $H^{n-1}(w^0)$; so a maximal minor of its matrix
is nonzero at $w^0$, hence nonzero on $H_T$, and $\varphi\otimes k$ is onto. By Nakayama's lemma
$\varphi$ is onto. So $S_b=\sum_PM_{bP}\Omega_P+\omega_{a(w)}\wedge y_b$ with $M_{bP}\in\mathcal
O$. Over the field of rational functions of $w$ the chamber forms are a basis of $H^{n-1}$, by
Proposition~\ref{prop:if} at a general $w$, so $M$ is the matrix of the $S_b$ in that basis.

The inverse. As in the proof of Theorem~\ref{thm:graphs}(a), pairing with $\Omega_Q$ kills
$\omega_{a(w)}\wedge\OSb^{\,n-2}$, now as rational functions of $w$, and (L2) gives $Z=MG$. So
$G^{-1}=Z^{-1}M$, with entries in $\mathcal O$, since $Z$ is a constant matrix of determinant
$\pm1$.

The count. By Lemma~\ref{lem:gram}(i) and Lemma~\ref{lem:distinct}, the only factor of the
denominators of $G$ that vanishes on $H_T$ is $\ell_T$, to the first power, so $A=\ell_TG$ has
entries in $\mathcal O$; and by Lemma~\ref{lem:gram}(ii), $\det G$ is $\ell_T^{-\kappa_T}$ times a
unit of $\mathcal O$, the factor $\ell_{T^c}^{\kappa_{T^c}}$ of the facet set $T^c$ being a unit.
So $\det A$ is $\ell_T^{\beta-\kappa_T}$ times a unit. Write
$A=U\operatorname{diag}(\ell_T^{e_1},\dots,\ell_T^{e_\beta})V$ with $U,V$ invertible over
$\mathcal O$, $e_i\ge0$ and $\sum_ie_i=\beta-\kappa_T$. Then
$G^{-1}=\ell_TA^{-1}=V^{-1}\operatorname{diag}(\ell_T^{1-e_i})U^{-1}$ has entries in $\mathcal O$,
so every $e_i\le1$. Hence exactly $\kappa_T$ of the $e_i$ are $0$: the reduction of $A$ modulo
$\ell_T$ has rank $\kappa_T$ over $k$, and that of $G^{-1}$ has rank $\beta-\kappa_T$. At a
general point of $H_T$ these ranks are attained, as in the proof of Theorem~\ref{thm:rank}.
\end{proof}

So the two halves of the facet hyperplanes of $Z_{\Gamma,m}$ behave in complementary ways: on
$H_S$, $S$ a facet set, $G$ is regular of rank $\beta-\kappa_S$ and $G^{-1}$ has a simple pole;
on $H_T$, $T^c$ a facet set, $G$ has a simple pole with coefficient of rank $\kappa_T$ and
$G^{-1}$ is regular of rank $\beta-\kappa_T$. The companion manuscript \cite[Theorem~6.3]{B}
identifies the coefficient of the pole: entry by entry it is zero or the product of Lam's form
for the items of $T$ and the Gram matrix of the comparison problem on $T^c$.

\subsection{Where facet hyperplanes meet}
The proof of Theorem~\ref{thm:meet} needs a bound on the poles of $G^{-1}$ by chains. It comes
from Lam's expansion of the pairing over nested sets. The matroid of $\cA_\Gamma$ is simple, and connected
because $\Gamma$ is: each edge $ij$ gives the circuit $\{x_i,\,x_j,\,x_i+x_j\}$. Following
\cite[Section~10.7]{Lam}, take the minimal building set: the connected proper flats together with the flat of all
hyperplanes. A set $N$ of connected proper flats is \emph{nested} if, for any $k\ge2$
pairwise incomparable members of $N$, the flat they span is neither connected and proper nor
the flat of all hyperplanes.

\begin{lemma}\label{lem:nested}
For $x,y\in\OSb^{\,n-1}$ with coefficients that are polynomials in the exponents,
$\langle x,y\rangle^{\dR}$ is a finite sum of terms $c/\prod_{F\in N}a_F$, with $c$ a polynomial
in the exponents and $N$ a nested set of $n-1$ connected proper flats.
\end{lemma}

\begin{proof}
On the top degree $\OS^n(\cA_\Gamma)$ of the Orlik--Solomon algebra, the derivation $\partial$ is
an isomorphism onto $\OSb^{\,n-1}$ \cite[Proposition~4.6]{Lam}, with inverse
$x\mapsto e_{x_n}\wedge x$, since $\partial(e_{x_n}\wedge x)=x-e_{x_n}\wedge\partial x=x$ for
$x\in\ker\partial$; and it preserves the form \cite[Corollary~5.12]{Lam}. (Our $\partial$ takes the
sign $(-1)^{i-1}$ on removing the $i$th of $k$ factors, Lam's the sign $(-1)^{k-i}$; they
differ by $(-1)^{k-1}$, which cancels in the form.) So $e_{x_n}\wedge x$ and $e_{x_n}\wedge y$ are combinations, with polynomial coefficients,
of the monomials $e_B$ over the bases $B$ of the matroid, and by bilinearity it suffices to
treat $\langle e_B,e_{B'}\rangle^{\dR}$. For the minimal building set
\cite[Section~10.7]{Lam}, Lam's Proposition~10.29 writes it as
$\sum_Nr(B,N)\,r(B',N)/\prod_{F\in N}a_F$, over the maximal nested sets $N$, which have $n-1$
elements, with integer coefficients $r(B,N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:meet}]
By hypothesis $\ell_T(w_0)\ne0$ for every pole set $T$, so $G$ is regular at $a(w_0)$
(Lemma~\ref{lem:gram}(i)). Choose a general line $w(z)=w_0+zv$ in the space of score vectors,
so that each $\ell_S(w(z))$, $S\in R$, vanishes to order exactly one at $z=0$, and write
$G(z)=G(a(w(z)))$. By Lemma~\ref{lem:gram}(ii), $\det G(z)$ vanishes to order exactly $K$ at
$z=0$: the factors $\ell_U$ that vanish at $w_0$ are those of $S\in R$, with exponents
$\kappa_S$.

The poles of $G(z)^{-1}$. By Lemma~\ref{lem:D}(i), $G^{-1}=Z^{-1}DZ^{-T}$ with
$D=(\langle S_b,S_c\rangle^{\dR})$, and the $S_b$ have polynomial coefficients; the identity
specialises to the line, since $\det G(z)$ is not identically zero. By
Lemma~\ref{lem:nested} each entry of $D$ is a sum of terms $c/\prod_{F\in N}a_F$ with $N$
nested. At the exponents \eqref{eq:exp} each connected proper flat has exponent $\ell_U(w)$,
$U\in\cC$, or a positive constant (Lemma~\ref{lem:dense}); so the factors $a_F(w(z))$ that
vanish at $z=0$ are those of $F=X_S$ with $S\in R$, each to order one. If $S_1,S_2\in R$ are
incomparable, the flat spanned by $X_{S_1}$ and $X_{S_2}$ consists of the hyperplanes containing
$\{x_i=0,\ i\in S_1\cup S_2\}$: it is $X_{S_1\cup S_2}$, connected because $\Gamma[S_1\cup S_2]$
is connected (both sets contain $n$), when $S_1\cup S_2\ne[n]$, and the flat of all hyperplanes
when $S_1\cup S_2=[n]$. Either way $X_{S_1}$ and $X_{S_2}$ do not lie in a common nested set.
Since $X_{S_1}\subseteq X_{S_2}$ exactly when $S_1\subseteq S_2$, the members $X_S$, $S\in R$,
of a nested set form a chain, of at most $L$ elements. So every term, and every entry of
$G(z)^{-1}$, has a pole of order at most $L$ at $z=0$.

The count. Over the local ring of the line at $z=0$ write
$G(z)=U\operatorname{diag}(z^{e_1},\dots,z^{e_\beta})V$ with $U,V$ invertible and $e_i\ge0$.
Then $\sum_ie_i=K$, and $\max_ie_i\le L$ is the order of the pole of $G(z)^{-1}$. So the number
of nonzero $e_i$, the corank of $G(a(w_0))$, lies between $\lceil K/L\rceil$ and $K$.

The span. As in the proof of Theorem~\ref{thm:rank},
$\Phi(x)=(\langle x,\Omega_Q\rangle^{\dR}(a(w_0)))_Q$ is a linear map from $H^{n-1}(w_0)$ onto
$\C^\beta$ that sends the class of $\Omega_P$ to the row of $G(a(w_0))$ indexed by $P$. It is an
isomorphism because $\dim H^{n-1}(w_0)=\beta(\Gamma)$: by Theorem~\ref{thm:nonres}, or, without
it, by Proposition~\ref{prop:dim}(iii) when some vertex or edge of $\Gamma$ lies in no member of
$R=\cU(w_0)$. So the span of the chamber forms has codimension $\Delta=\beta-\operatorname{rank}
G(a(w_0))$, the corank. When the members of $R$ are pairwise incomparable, $L=1$ and
$\Delta=K$.
\end{proof}

\begin{remark}[nested families: an observation]\label{rem:nestedobs}
For a chain $C=(S_1\subset\cdots\subset S_k)$ of facet sets put
$\kappa(C)=\beta(\Gamma[S_1])\,\beta(\Gamma[S_2\setminus S_1])\cdots
\beta(\Gamma[S_k\setminus S_{k-1}])\,\beta(\Gamma[S_k^c])$, so that $\kappa(S)=\kappa_S$. In every
computed case (Section~\ref{sec:comp}, $544$ families on four and five vertices, $152$ of them
with a chain $C$ of length at least two and $\kappa(C)>1$) the drop is
\[
\Delta=\sum_{C}(-1)^{|C|-1}\kappa(C),
\]
the sum over the nonempty chains $C$ of members of $R$. For incomparable families this is
Theorem~\ref{thm:meet}. For complete graphs with any positive weights it is proved in
\cite[Theorem~5.5]{B}, for cycles in \cite[Corollary~B.2]{R}, and, through the reduction to blocks
\cite[Theorem~4.5, Corollary~B.3]{R}, the corank is determined for every graph whose blocks are
cycles, single edges or complete graphs; for other graphs and nested families it is not proved.
\end{remark}

\section{The score equations in the chamber basis}\label{sec:trace}

\subsection{The two sides}
For generic exponents and rational top forms $\Omega=h\,d^dx$, $\Omega'=h'\,d^dx$ on the
complement of an arrangement in $\C^d$ with master function $\varphi=\prod_Hf_H^{a_H}$,
Lam \cite[Definition~16.2]{Lam} considers the sum over the critical points
\[
A(\Omega,\Omega')=\sum_{p}\frac{h(p)\,h'(p)}{\det\bigl(\partial^2\log\varphi/\partial x_i\partial x_j\bigr)(p)} ,
\]
a rational function of the exponents, and states that for the canonical forms of two
topes of a projective arrangement and generic exponents with $\sum_Ha_H=0$ it equals
$\langle\Omega_P,\Omega_Q\rangle^{\dR}$ \cite[Theorem~17.2]{Lam}. For topes $P$, $Q$ the
flag sum reads
$\langle\Omega_P,\Omega_Q\rangle^{\dR}=\sum_{F_\bullet}\Res_{F_\bullet}\Omega_P\,\Res_{F_\bullet}\Omega_Q\big/\prod_{i}a_{F_i}$,
and in particular
$\langle\Omega_P,\Omega_P\rangle^{\dR}=\sum1/\prod_ia_{F_i}$ over the flags of faces of $P$.

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
In the coordinates $u=\log t$,
$\log\varphi_w=-\sum_{i<n}w_iu_i+f(u)$ with $\partial f/\partial u_i=W_i$, so the Hessian
of $\log\varphi_w$ in $u$ is $J_W$. At a critical point
$\Hess_u=\operatorname{diag}(t)\,\Hess_t\,\operatorname{diag}(t)$, which gives the first
equality. For the second, let $a^0=a(w)$. By the implicit function theorem the
$\beta(\Gamma)$ nondegenerate critical points continue analytically to all exponent
vectors $a$ near $a^0$ with $\sum_Ha_H=0$. For generic $a$ the master function has
exactly $\beta(\Gamma)$ critical points \cite{OT,Huh}, so these are all of them, and the
critical sum is an analytic function of $a$ near $a^0$. On a dense set of such $a$ it
equals Lam's rational function up to the sign discussed in Remark~\ref{rem:sign}. A
rational function on complex affine space that is bounded, off its poles, on a complex
neighbourhood of a point is regular at that point, so the flag sum is regular at $a^0$ and takes the value of the critical sum, with that sign.
For a real $w$ with $w_i<0$ for all $i<n$ every exponent of $\cD_\Gamma$ is positive, and
the hypothesis holds by \cite[Theorem~1.2 and Lemma~3.2]{G}: there is one nondegenerate
critical point in each bounded chamber, and no other. The statements on the poles and on
the determinant are Corollary~\ref{cor:poles} below.
\end{proof}

\begin{remark}[the sign]\label{rem:sign}
In dimension $d=1$, take the segment $P=(0,1)$ with $\varphi=x^{a_0}(1-x)^{a_1}$ and
$h_P=1/(x(1-x))$. The flag sum is $\langle\Omega_P,\Omega_P\rangle^{\dR}=1/a_0+1/a_1$, while
at the critical point $x=a_0/(a_0+a_1)$ one finds
$h_P^2/(\log\varphi)''=-(a_0+a_1)/(a_0a_1)$. So with the flag formula as used here and
$\varphi=\prod f^{a}$, the critical sum equals $(-1)^d$ times the flag sum for $d=1$. In the
source's proof the factor enters at its (18.2), which compares a pushforward along the map to the
exponents with the critical sum and is justified there by a direct calculation
\cite[Section~18.4]{Lam}. That calculation runs as follows. Take coordinates in which the
hyperplanes $b_1,\dots,b_d$ of a basis are $x_j=0$, and let only their exponents vary. The
critical equations are $F(x,a)=\nabla\log\varphi=0$, with $\partial F/\partial a_{b_j}$ the
vector with entry $1/x_j$ in place $j$; differentiating $F(x,a(x))=0$ gives
$\operatorname{Hess}+\operatorname{diag}(1/x)\,\partial a/\partial x=0$, so the map
$x\mapsto(a_{b_j})_j$ has Jacobian determinant $(-1)^d\prod_jx_j\,\det\operatorname{Hess}$.
(Lam's own Example~18.9, $dz=-da_e/q'(z)$, shows the sign for $d=1$.) Given the
identity up to one universal sign $\varepsilon$, positivity also forces $\varepsilon=(-1)^d$ in
every dimension $d$; it is enough to see this on the arrangements $\cD_\Gamma$, one in each
dimension. For real exponents that are positive on all finite hyperplanes,
$\log|\varphi|$ is strictly concave on a bounded chamber $P$, so at its critical point in
$P$ the Hessian is negative definite and its determinant has sign $(-1)^d$; every critical
point lies in a bounded chamber \cite[Lemma~3.2]{G}; and
$\sum_ph_P(p)^2/\det\Hess(p)$ therefore has sign $(-1)^d$, and is not zero because
$h_P$ does not vanish at the critical point inside $P$. The flag sum
$\langle\Omega_P,\Omega_P\rangle^{\dR}$, on the other hand, is a sum of terms
$1/\prod a_F$ over flats of the faces of $P$, whose exponents are sums of positive
exponents. The sign was also confirmed directly: exactly for $n=3$, where it is $+1$,
and numerically for the unit round robin with $n=4$, where it is $-1$
(Section~\ref{sec:comp}).
\end{remark}

\begin{corollary}[poles]\label{cor:poles}
The entries $\langle\Omega_P,\Omega_Q\rangle^{\dR}(a(w))$ have poles only on the
hyperplanes $H_T$ of the pole sets $T$ with $\Gamma[T^c]$ connected, and on each of these
hyperplanes some entry has a pole. Where an entry has a pole, the fibre of the score map is
not $\beta(\Gamma)$ nondegenerate points of the complement. For the unit round robin the
determinant of the Gram matrix is as in Theorem~\ref{thm:trace}.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:gram}(i), the entries are regular off these $H_T$, and $\det G$ has the
factor $\ell_T^{-\kappa_T}$ with $\kappa_T\ge1$, which cannot cancel since no other factor
is proportional to $\ell_T$ (Lemma~\ref{lem:distinct}). The statement on the fibre is
Theorem~\ref{thm:trace}. For the unit round robin, Lemma~\ref{lem:beta} gives the exponents and
Proposition~\ref{prop:cn} the constant.
\end{proof}

On a hyperplane $H_T$ with $n\notin T$ no cancellation between flag terms is involved. By the
proof of Lemma~\ref{lem:dense}, the exponent of any flat at $a(w)$ is $\ell_U(w)$ plus a
nonnegative constant, $U$ being the zero set of a general point of the flat, and such a function
is proportional to $\ell_T$ only for $U=T$ with constant $0$, that is for $X_T$ itself, or for
$U=T^c\ni n$, a flat containing $x_n$. So a single flag term of a bounded chamber has a pole on
$H_T$ only if a face spans $X_T$, which Lemma~\ref{lem:faces} excludes when $\Gamma[T^c]$ is
disconnected. In particular the trace is regular along the discriminant of the score map away
from the hyperplanes $H_T$: solutions collide inside the complement without producing a pole.

\begin{proposition}[the constant]\label{prop:cn}
For the unit round robin,
\[
c_n=\prod_{\substack{2\le p\le q\\ p+q\le n}}(pq)^{-N_{p,q,r}\,b_{p,q}\,b_r},\qquad
r=n-p-q,\quad N_{p,q,r}=\frac{n!}{p!\,q!\,r!\,(1+\delta_{pq})},
\]
where $b_{p,q}=\sum_{k=2}^{p}(-1)^{p+k}S(p,k)\,(k-2)!\,(k-1)^q$ is the beta invariant of the
graphic matroid of $K_{p,q}$, with $S(p,k)$ the Stirling numbers of the second kind, and
$b_0=1$, $b_r=2a(r)$ for $r\ge1$. So $c_3=1$, $c_4=4^{-3}$, $c_5=4^{-30}6^{-10}$ and
$c_6=4^{-270}6^{-120}8^{-15}9^{-50}$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gram}(ii), $c_n=\prod_Xa_X^{-\beta(\cA|_X)\beta(\cA/X)}$ over the balanced
flats $X$; none contains $x_n$, so all stand in the denominator of (L3). For the unit round robin a
balanced flat is $X_{T_+,T_-}$ with $|T_+|=p$, $|T_-|=q$, and $X_{T_+,T_-}=X_{T_-,T_+}$; so for
$p\le q$ there are $N_{p,q,r}$ of them. Their crossing graph is $K_{p,q}$, with exponent $pq$.
Edges ($p=q=1$) have exponent $1$, and the stars $K_{1,q}$, $q\ge2$, are not $2$-connected,
so only $2\le p\le q$ contribute. The localization at $X_{T_+,T_-}$ consists of the hyperplanes
$x_i+x_j$, $i\in T_+$, $j\in T_-$; after $x_j\mapsto-x_j$ on $T_-$ it is the graphic
arrangement of $K_{p,q}$. Its characteristic polynomial is $\chi(\lambda)/\lambda$ for the
chromatic polynomial
$\chi(\lambda)=\sum_kS(p,k)\,\lambda(\lambda-1)\cdots(\lambda-k+1)\,(\lambda-k)^q$, obtained by
colouring the side of size $p$ with exactly $k$ colours in all ways and the other side with
the remaining ones. The beta invariant is the derivative at $1$ of the
characteristic polynomial, times $(-1)^{p+q}$, the rank being $p+q-1$ \cite{Crapo}. The term $k=1$ has a zero of
order $q\ge2$ at $1$, and for $k\ge2$ the derivative of
$(\lambda-1)\cdots(\lambda-k+1)(\lambda-k)^q$ at $1$ is $(-1)^{k+q}(k-2)!\,(k-1)^q$; this gives
$b_{p,q}$.

On $X_{T_+,T_-}$ use the coordinates $y=x_i$ $(i\in T_+)$ and $x_k$ for the $r$ items
$k\notin T_+\cup T_-$. The restricted hyperplanes are $y=0$ (from the $x_i$, $i\in T_\pm$, and
the edges inside $T_\pm$), $x_k=0$, $x_k\pm y=0$ (from the edges to $T_\pm$; both signs occur
since $p,q\ge1$), and $x_k+x_l=0$. For a large prime $s$ the characteristic polynomial at $s$ counts the
points of $\mathbb F_s^{\,r+1}$ off these hyperplanes \cite{Ath}: $y\ne0$ gives a factor
$s-1$, and after $y=1$ the $x_k$ lie in $\mathbb F_s^\times\setminus\{\pm1\}$, which consists
of $(s-3)/2$ pairs $\{c,-c\}$, with $x_k\ne-x_l$ for $k\ne l$. Items in the same pair must
carry the same sign, so the characteristic polynomial is
$(s-1)\sum_jS(r,j)\prod_{i=0}^{j-1}(s-3-2i)$. Its
derivative at $1$ is $\sum_jS(r,j)\,j!\,(-2)^j$, and the beta invariant of this arrangement
of rank $r+1$ is $b_r=\sum_jS(r,j)\,j!\,2^j(-1)^{r-j}$. Its exponential generating function is
$\sum_j(2(1-e^{-x}))^j=e^x/(2-e^x)=-1+2/(2-e^x)$, and $1/(2-e^x)$ generates the ordered Bell
numbers; so $b_0=1$ and $b_r=2a(r)$ for $r\ge1$. For the values, $b_{2,q}=1$ and
$b_{3,3}=5$.
\end{proof}

The values $c_3$ and $c_4$ agree with the Gram determinants computed exactly in
Section~\ref{sec:trace}; $c_5$ and $c_6$ are the formula evaluated, and no Gram determinant
for $n\ge5$ was computed.

\subsection{Three items}\label{sec:n3}
For the unit round robin with $n=3$ and the chambers ordered $(\{1\},\{2\})$, $(\{2\},\{1\})$,
$(\{1,2\})$, the matrix $\bigl(\langle\Omega_B,\Omega_{B'}\rangle^{\dR}\bigr)$ is
{\small\[
\frac1{w_1w_2(w_1+w_2-1)}\begin{pmatrix}
w_2(w_1-1)(w_1+w_2-2) & w_1w_2 & w_2(w_1+w_2-2)\\
w_1w_2 & w_1(w_2-1)(w_1+w_2-2) & w_1(w_1+w_2-2)\\
w_2(w_1+w_2-2) & w_1(w_1+w_2-2) & N_{33}
\end{pmatrix},
\]}
with $N_{33}=w_1^2w_2-w_1^2+w_1w_2^2-3w_1w_2+2w_1-w_2^2+2w_2$, and its determinant is
$(w_1-2)(w_2-2)(w_1+w_2-3)/(w_1w_2(w_1+w_2-1))$. Here $(-1)^{n-1}=1$, and the critical
sums, computed exactly as traces in the coordinate ring of the fibre, agree entry by
entry at the seven points $w=(-1,-1)$, $(-\tfrac37,-\tfrac52)$, $(1,1)$,
$(\tfrac23,\tfrac54)$, $(\tfrac73,-\tfrac25)$, $(-1,1)$, $(\tfrac52,\tfrac52)$. At
$w=(1,1)$, the centre of $\Pi_3$, the matrix is the permutation matrix of the
transposition of the two triangles plus the unit entry of the square. At $w=(-1,-1)$ it
is $\tfrac13\bigl(\begin{smallmatrix}8&-1&-4\\-1&8&-4\\-4&-4&11\end{smallmatrix}\bigr)$.

\subsection{Four items}
For the unit round robin with $n=4$ the $91$ entries were compared with the critical sums at
$(w_1,w_2,w_3)=(-1,-1,-1)$, $(-\tfrac13,-\tfrac57,-2)$,
$(-\tfrac32,-\tfrac15,-\tfrac4{11})$, $(-\tfrac73,-\tfrac29,-\tfrac12)$, the $13$ solutions found
by damped Newton steps in $60$-digit arithmetic (gradient below $10^{-56}$, all Hessian
determinants negative); all agree to relative error below $10^{-57}$, a numerical check. Without the factor
$(-1)^{n-1}=-1$ every entry has the wrong sign. The determinant, evaluated exactly at
four rational points, is
\[
\det G=-\tfrac1{64}\prod_{4\in S\subsetneq[4]}\ell_S^{\,m_S}\Big/\prod_{\emptyset\ne T\subseteq[3]}\ell_T^{\,m_T},
\qquad m_S=a(|S|-1)\,a(3-|S|),
\]
in agreement with Corollary~\ref{cor:poles}.

\section{The pushforward under the score map}\label{sec:push}

Every $x\in\OSb^{\,n-1}$ is a rational $(n-1)$-form on the complement of $\cD_\Gamma$; write
$x=\hat h_x\,du_1\wedge\cdots\wedge du_{n-1}$ with $u=\log t$. The score map
$W=(W_1,\dots,W_{n-1})$ from the complement to the space of score vectors, in the coordinates
$w_1,\dots,w_{n-1}$, is generically finite of degree $\beta(\Gamma)$ \cite{G}. The pushforward
of a rational top form along it is the rational form
$W_*x=\sum_p\hat h_x(p)\det J_W(p)^{-1}\,dw_1\wedge\cdots\wedge dw_{n-1}$, the sum over the
fibre, at the $w$ where the fibre consists of $\beta(\Gamma)$ nondegenerate points. Put
$\Omega_0=\dlog t_1\wedge\cdots\wedge\dlog t_{n-1}$, so that $\hat h_{\Omega_0}=1$.

\begin{proposition}\label{prop:allpairs}
Under the hypothesis of Theorem~\ref{thm:trace}, for all $x,y\in\OSb^{\,n-1}$,
\[
\sum_p\hat h_x(p)\hat h_y(p)/\det J_W(p)=(-1)^{n-1}\langle x,y\rangle^{\dR}(a(w)),
\]
and the right side is regular at $a(w)$.
\end{proposition}

\begin{proof}
For generic exponents $a$ with $\sum_Ha_H=0$ both sides, the critical sum and the flag sum, are
bilinear, and both vanish when $y\in\omega_a\wedge\OSb^{\,n-2}$: the flag sum by (L1), and the
critical sum because $\omega_a=\sum_i(\partial\log\varphi/\partial u_i)\,du_i$ vanishes at every
critical point, so that the coefficient of $\omega_a\wedge z$ does too; the same holds in $x$.
The chamber forms are a basis modulo $\omega_a\wedge\OSb^{\,n-2}$ \cite[Theorem~7.6]{Lam}, and
on them the two sides agree by the proof of Theorem~\ref{thm:trace}. So they agree for all $x,y$
and generic $a$, and the specialisation to $a(w)$ is the argument in the proof of
Theorem~\ref{thm:trace}.
\end{proof}

\begin{theorem}\label{thm:push}
For every $x\in\OSb^{\,n-1}$, as rational forms in $w$,
\[
W_*x=(-1)^{n-1}\,\langle x,\Omega_0\rangle^{\dR}\big|_{a=a(w)}\;dw_1\wedge\cdots\wedge dw_{n-1}.
\]
For a bounded chamber $P$ let $\epsilon_P=\prod_{i<n}\operatorname{sign}t_i$ on $P$. Then
\[
W_*\Omega_P=\epsilon_P\sum_{U_\bullet}\frac{dw_1\wedge\cdots\wedge dw_{n-1}}
{\prod_{k=1}^{n-1}\bigl(\sum_{i\in U_k}w_i-m(\Gamma[U_k])\bigr)},
\]
the sum over the chains $U_1\subset\cdots\subset U_{n-1}=[n-1]$ with $|U_k|=k$ such that, for
every $k$, the closure of $P$ has a face spanning the slice of $X_{U_k}$. For the round robin and
$P=C_B$ these chains are those of the order ideals of $P_B$, that is, the linear extensions
$\sigma$ of $P_B$, and for the unit round robin
\[
W_*\Omega_B=\prod_{i<n}\epsilon_i\sum_{\sigma}\frac{dw_1\wedge\cdots\wedge dw_{n-1}}
{\prod_{k=1}^{n-1}\bigl(w_{\sigma(1)}+\cdots+w_{\sigma(k)}-\binom k2\bigr)} .
\]
\end{theorem}

\begin{proof}
At a $w$ satisfying the hypothesis of Theorem~\ref{thm:trace}, the first formula is
Proposition~\ref{prop:allpairs} with $y=\Omega_0$. These $w$ contain the real $w$ with $w_i<0$
for all $i<n$, a Zariski dense set, and both sides are rational, so the formula holds as an
identity of rational forms.

The form $\Omega_0$ is the canonical form of the tope on which every coordinate is positive (a
simplex of the projective space, with facets the $x_i=0$, $i\le n$), so
$\Res_{F_\bullet}\Omega_0\ne0$ exactly on the flags of coordinate flats $X_{U_1}\subset\cdots$.
The terms of $\langle\Omega_P,\Omega_0\rangle^{\dR}$ are therefore the flags of coordinate flats
spanned by faces of the closure of $P$; since $P$ is bounded, $n\notin U_k$, and the exponent of
$X_{U_k}$ is $\ell_{U_k}(w)$, whether or not $\Gamma[U_k]$ is connected. For the product of the
two residues along such a flag, take the residue along $t_{\sigma(1)}=0$, then along
$t_{\sigma(2)}=0$, and so on, where $U_k=U_{k-1}\cup\{\sigma(k)\}$. The residue of the canonical
form of a polytope that lies on the side $s\,t_j>0$ of a facet $t_j=0$ is $s$ times the
canonical form of the facet, oriented so that $dt_j$ followed by its orientation is the ambient
one; $\Omega_0$ behaves in the same way with $s=1$. On the relative interior of the face
spanning $X_{U_{k-1}}$ the coordinates that vanish are exactly those in $U_{k-1}$
(Lemma~\ref{lem:faces}), so $t_{\sigma(k)}$ does not vanish there, and since the face lies in the
closure of $P$ it has the sign it has on $P$, by continuity. So the product
of the two residues is $\prod_k\operatorname{sign}_P t_{\sigma(k)}=\epsilon_P$; any fixed residue
convention multiplies both residues by the same sign. With
$(-1)^{n-1}/\prod_k\ell_{U_k}=1/\prod_k(-\ell_{U_k})$ this gives the second formula.

For the round robin, in the coordinates $r$ the closure of $C_B$ is the order polytope of
$P_B$. The zero set of a point of an order polytope is an order ideal, since $0\le r_i\le r_j$
for $i$ below $j$. Conversely, for an order ideal $U$ the set $\{r_i=0,\ i\in U\}$ meets the
order polytope in a face containing a point with $r_i=0$ exactly on $U$ (distinct values in
$(0,1)$, increasing along a linear extension, on the rest), which spans $\{r_U=0\}$. By the
second statement of Lemma~\ref{lem:faces}, a face spanning $X_U$ has a point with zero set exactly
$U$. So the chains are the chains of order ideals, which correspond to the linear extensions by
$\sigma(k)=U_k\setminus U_{k-1}$. Here $\epsilon_P=\prod\epsilon_i$ and
$m(\Gamma[U_k])=\binom k2$.
\end{proof}

For $x=\Omega_0$ and the unit round robin the flags of
$\langle\Omega_0,\Omega_0\rangle^{\dR}$ are the $n!$ chains of subsets of $[n]$, and
$W_*\Omega_0=\sum_\sigma dw/\prod_k(-\ell_{\{\sigma(1),\dots,\sigma(k)\}})$, the sum over the
permutations of $[n]$. This is the canonical form of the permutohedron $\Pi_n$ by the dual-volume
formula \cite[Section~7.4]{AHBL}, the dual of $\Pi_n$ being simplicial with unimodular facets, in
agreement with the pushforward statement of \cite[Claim~4]{AHL} for this case. The source's proof
of \cite[Theorem~17.2]{Lam} uses such pushforwards, along maps to spaces of exponents on which only
the exponents of a basis vary \cite[(18.2)]{Lam}; the score map is one, for the coordinate
hyperplanes.

\begin{remark}[the score map on a chamber]\label{rem:noninj}
The score map need not be injective on a bounded chamber. For $n=3$ and the square
$C_{(\{1,2\})}=(-1,0)^2$,
$W_1-W_2=(t_1-t_2)\bigl(1/(t_1+t_2)+1/((1+t_1)(1+t_2))\bigr)$, which vanishes off the diagonal
on the curve $(t_1+2)(t_2+2)=3$; so the two points $(-\tfrac25,-\tfrac18)$ and
$(-\tfrac18,-\tfrac25)$ of the square have the same scores
$(w_1,w_2)=(\tfrac2{21},\tfrac2{21})$. For every $n\ge3$, at the point of the cube
$C_{([n-1])}$ with all $t_i=-\rho$, $\rho=(\sqrt n-1)/(\sqrt n+1)$, the Jacobian is
$J_W=-\tfrac14\mathbf 1\mathbf 1^T$, of corank $n-2$, so the score map is not a local
diffeomorphism there; the scores are $(n-1-\sqrt n)/2>0$. Both examples have positive scores,
so they do not conflict with the single solution in each bounded chamber when all $w_i<0$
\cite{G}.
\end{remark}

\section{Computations}\label{sec:comp}

The computations are exact, in rational arithmetic or modulo a prime, unless labelled numerical
or probabilistic. Each has a control that must fail, and does. A full rank modulo a prime proves
full rank over $\Q$, and a dimension $\beta(\Gamma)$ of $H^{n-1}(w)$ computed modulo a prime is
exact, since the true dimension lies between $\beta(\Gamma)$ and the computed one.

\emph{Canonical forms.} The recursive definition of a canonical form was checked for the sum over
linear extensions at every face of all $3+13+75$ bounded chambers with $n=3,4,5$: poles only on
facets, and residues equal to the forms of the facets with the boundary orientation (control:
the sum with permutation signs keeps a pole on a wall). Proposition~\ref{prop:block} and
Corollary~\ref{cor:single} agree with the sum over linear extensions for all bounded chambers with
$n\le5$ and one representative of each multiset of block sizes for $n=6$. The expansions of the
chamber forms in a basis of the Orlik--Solomon algebra are integral for $n=3,4$.

\emph{The unit round robin.} Theorem~\ref{thm:basis} was checked for $n=3$ in both directions and for
$n=4$ on each hyperplane, as in Section~\ref{sec:roundrobin}. For $n=4$, on three random
lines the greatest common divisor of sampled maximal minors has degree $15=3+3\cdot1+3\cdot3$ and
vanishes only on the seven hyperplanes $H_S$ with $4\in S$, with the multiplicities of the table.
The trace formula was checked as in Section~\ref{sec:trace} (control for $n=3$: the flag sum with
absolute values of the residues).

\emph{Graphs on three or four vertices.} For all fourteen cases of a graph with a normalised vertex
up to symmetry, with $m=1$, and four of them with unequal $m$: the number of bounded chambers, the
chamber forms, and the rank of the stacked matrix at $368$ points, general points of every $H_U$
and of every intersection of the hyperplane of an open set with another $H_U$, agree with
Theorem~\ref{thm:graphs}(c); on random lines the forms fail at $225$ points, all on hyperplanes of
facet sets.

\emph{The set $B'$ for every positive $m$.} For all $73$ cases of a connected graph on at most five
vertices with a normalised vertex, up to symmetry, the conditions defining $B'$ are linear in
$(w,m)$. Every inclusion-minimal family of non-facet sets of $\cC$ covering all vertices and edges
was decided exactly, by a facet set whose $\ell_S$ lies in its span, a certificate of
infeasibility, or a witness $(w,m)$. The set $B'$ is empty for every $m$ in $46$ cases; of the
other $27$, three are $2$-connected, the cases of Example~\ref{ex:five}.

\emph{Five vertices, $m=1$, modulo a prime near $2^{61}$.} For the three cases of
Example~\ref{ex:five}, the wheel with its hub normalised and $K_{2,3}$ with a vertex of degree
three normalised $(\beta=7,15,17,31,7)$, the forms are a basis at a general point, and on a random
line they fail only on hyperplanes of facet sets. For Example~\ref{ex:five} the forms are a basis
at the isolated points of $B'$ and at general points of its lines and planes, and along each line,
and along random lines in each plane, the rank of $\omega_w\wedge$ does not drop; this last test
is probabilistic, resting on the greatest common divisor of two random combinations of maximal
minors.

\emph{Nonresonance.} The identities $\sum_{H\supseteq X_U}\nu(H)=|\delta U|$ and $\sum_H\nu(H)=0$
of Step~4 hold for all $142$ connected graphs on at most six vertices and every proper nonempty
$U$, the hyperplanes containing $X_U$ being found by linear algebra. For the $30$ connected graphs
on at most five vertices all flats were enumerated: every connected proper flat with a nonconstant
exponent is an $X_U$ with $U\in\cC$ ($552$ flats), and the others have positive constant exponents
($238$). For every connected graph on four vertices and every normalised vertex, $m=1$, the whole
Aomoto complex was computed at $114$ points, among them a point of every maximal intersection of
hyperplanes $H_U$ whose sets cover every vertex and edge: always $H^0=H^1=H^2=0$ and
$\dim H^3=\beta(\Gamma)$. For the three cases of Example~\ref{ex:five}, $\dim H^4(w)=\beta(\Gamma)$
at $1667$ points, one on each subspace of $B'(\Gamma)$ cut out by a covering family and one on each
maximal covering intersection, facet hyperplanes included. Control: for the braid arrangement of
Remark~\ref{rem:nonres}, every line lies on exactly two triple points, and $H^1$ of the Aomoto
complex is $1$ at three choices of $(u,v,w)$ and $0$ at three generic exponents.

\emph{The pole side.} Theorem~\ref{thm:polerank} was checked for every connected graph on four
vertices and every normalised vertex, $m=1$, from the flag sums over the face lattices, at two
general points of every $H_T$ with $\Gamma[T^c]$ connected ($98$ points): the coefficient of the
pole has rank $\kappa_T$, and $G^{-1}$ is regular, tested by the rank of the block matrix of the
first two Taylor coefficients of $\ell_TG$ along a line. No flag term has two factors vanishing on
$H_T$, so $(\ell_T^2G)|_{H_T}=0$. Controls: the facet-side value $\beta-\kappa_T$ fails at all
$98$ points, and at the $26$ points on $H_T$ with $\Gamma[T^c]$ disconnected there is no pole.

\emph{Intersections of facet hyperplanes.} Theorem~\ref{thm:meet} was checked modulo a prime, with a
second prime and fresh evaluation points for every nested family (probabilistic in the drop, exact
in the dimension), at a point where exactly the given $\ell_S$ vanish: for the unit round robin on four
items, all $42$ families of one to three facet sets that have such a point; for the wheel with a
rim vertex normalised, all $269$ such families of at most three sets, eight of them covering every
vertex and edge; for the unit round robin on five items, all families of one or two sets, every chain of
three and a random sample of other triples, $233$ in all. Every drop lies within the bounds, and
equals $K$ for every incomparable family. The control, $\Delta=K$ for nested families, fails at
all $24$, $187$ of $192$, and $152$ nested families respectively; the five nested families of the
wheel with $\Delta=K$ have $\kappa(C)=0$ in the notation of Remark~\ref{rem:nestedobs}. The lower
bound is attained, for instance by $\{4\},\{1,4\},\{2,4\}$ on four items ($K=5$, $\Delta=3$). At
the point of the wheel on $H_{\{1,2,4\}}$ and $H_{\{1,2,4,5\}}$, $K=10$, $L=2$ and $\Delta=7$,
within the bounds.

\emph{Further checks.} For every connected graph on four vertices and every normalised vertex
($m=1$), no bounded chamber has a face spanning $X_T$ for a pole set $T$ with $\Gamma[T^c]$
disconnected, and the diagonal entries of the pairing are regular on those $H_T$ (control: the
other pole sets). Along lines crossing $H_{\{4\}}$, $H_{\{1,4\}}$, $H_{\{1,2,4\}}$ the inverse of
the $13\times13$ Gram matrix, computed over $\Q(s)$, has poles of order exactly one (control: the
square of $G$, order two). For eight cases on five vertices (those above, the wheel with a rim
vertex normalised, the $5$-cycle and the unit round robin), at two general points of every facet
hyperplane, $183$ points in all, the cohomology has dimension $\beta(\Gamma)$, which is exact, and
the span has dimension $\beta(\Gamma)-\kappa_S$, which rests on two primes (control: a drop of one
everywhere). The characteristic polynomials in the proof of Proposition~\ref{prop:cn} were
computed for $K_{2,2}$, $K_{2,3}$, $K_{3,3}$ and $r\le3$, and $c_4,c_5,c_6$ from every balanced flat
enumerated (controls: $a(r)$ for $2a(r)$, or ordered pairs). Theorem~\ref{thm:push} was checked for
$n=3$ at three score vectors, and for $n=4$ at three with $w_i<0$, all $13$ chambers and
$\Omega_0$, to relative error below $10^{-50}$ (control: without $\prod\epsilon_i$ it fails).
Remark~\ref{rem:noninj} was checked exactly.

\section{Questions}

Theorem~\ref{thm:graphs}(b) rests on a nonresonance theorem for local systems. A proof inside
the Aomoto complex itself, for instance by deletion and contraction on an edge inside an open
set, would remove that dependence; the smallest cases that the arguments of
Section~\ref{sec:basis} and Appendix~\ref{sec:blocks} leave to it are those of Example~\ref{ex:five}. For nested families of
facet sets Theorem~\ref{thm:meet} gives bounds only; the computed drops fit an
inclusion--exclusion over chains (Remark~\ref{rem:nestedobs}), proved for complete graphs in
\cite[Theorem~5.5]{B} and for cycles in \cite[Corollary~B.2]{R}, with the corank for graphs glued
from these blocks and single edges in \cite[Corollary~B.3]{R}, and open for other graphs. Also open are a closed formula for the numerators $N_B$ of
runs of blocks of size at least two, and the image of a bounded chamber under the score map.

\appendix

\section{Blocks and small graphs}\label{sec:blocks}
This appendix decides Theorem~\ref{thm:graphs}(c) for many graphs without
Theorem~\ref{thm:nonres}, by reducing to blocks and computing the small cases.

\begin{proposition}[reduction to blocks]\label{prop:blocks}
Let $v$ be a cut vertex, $\Gamma=\Gamma_1\cup\Gamma_2$ with
$V(\Gamma_1)\cap V(\Gamma_2)=\{v\}$ and $n\in V(\Gamma_1)$ $(n=v$ allowed$)$. For a score
vector $w$ of $\Gamma$ let $w^{(1)}$, $w^{(2)}$ be the score vectors of $\Gamma_1$, $\Gamma_2$
with $w^{(k)}_i=w_i$ for $i\ne v$ and
$w^{(k)}_v=m(\Gamma_k)-\sum_{i\in V(\Gamma_k)\setminus v}w_i$, so that
$w^{(1)}_v+w^{(2)}_v=w_v$. Normalise $n$ in $\Gamma_1$ and $v$ in $\Gamma_2$. Then
\begin{enumerate}[leftmargin=2em]
\item $\dim H^{n-1}(\Gamma,w)=\dim H^{\mathrm{top}}(\Gamma_1,w^{(1)})\cdot\dim
H^{\mathrm{top}}(\Gamma_2,w^{(2)})$, and $\beta(\Gamma)=\beta(\Gamma_1)\beta(\Gamma_2)$;
\item the facet sets of $(\Gamma,n)$ are the sets $S_1$ and $S_1\cup V(\Gamma_2)$ for the
facet sets $S_1$ of $(\Gamma_1,n)$, according as $v\notin S_1$ or $v\in S_1$, and the sets
$V(\Gamma_1)\cup S_2$ for the facet sets $S_2$ of $(\Gamma_2,v)$; and $\ell^\Gamma$ of each
equals $\ell^{\Gamma_1}_{S_1}(w^{(1)})$, respectively $\ell^{\Gamma_2}_{S_2}(w^{(2)})$.
\end{enumerate}
Hence the chamber forms of $(\Gamma,n)$ are a basis at $w$ if and only if those of
$(\Gamma_1,n)$ are a basis at $w^{(1)}$ and those of $(\Gamma_2,v)$ at $w^{(2)}$, and
the equivalence ``basis if and only if $\ell_S(w)\ne0$ for every facet set $S$'' holds for
$(\Gamma,n)$ at every $w$ if and only if it holds for $(\Gamma_1,n)$ and $(\Gamma_2,v)$ at every
score vector.
\end{proposition}

\begin{proof}
(1) With $x_v$ at infinity the affine arrangement is the product of those of $\Gamma_1$
and $\Gamma_2$ with $x_v$ at infinity. Its Orlik--Solomon algebra is the tensor product
\cite{OTbook}, $\omega_w=\omega_1\otimes1+1\otimes\omega_2$, and the finite exponents of
$\Gamma_k$ are those of $w^{(k)}$; the exponent at infinity is then $-w^{(k)}_v$, as the
sum is $0$. The K\"unneth formula gives the top degree, and by
Section~\ref{sec:flats} the hyperplane at infinity of each factor may be chosen freely.
Bounded chambers of a product are products. (2) If $v\notin S$, then $S$, being connected
and avoiding the cut vertex, lies in $V(\Gamma_1)\setminus v$; if $v\in S$, then $S^c$
lies on one side. Connectivity transfers because a path through the other side can be
shortened at $v$, and the $\ell$'s agree by a direct computation using
$\sum_iw_i=m(\Gamma)$. The last statement follows from (1), (2) and
Proposition~\ref{prop:crit} for the three pairs: each top cohomology has dimension at
least $\beta$, so the product is $\beta(\Gamma)$ exactly when both factors are minimal,
and $w\mapsto(w^{(1)},w^{(2)})$ is a bijection.
\end{proof}

The proposition does not use Theorem~\ref{thm:nonres}; nor does the following theorem, which
settles Theorem~\ref{thm:graphs}(c) for many graphs independently of it.

\begin{theorem}\label{thm:cases}
By Propositions~\ref{prop:dim}, \ref{prop:crit} and~\ref{prop:blocks} alone, the chamber
forms are a basis of $H^{n-1}(w)$ exactly when $\ell_S(w)\ne0$ for every facet set $S$, for
every choice of the normalised item
and every positive $m$, when $\Gamma$ is a tree, a cycle or a complete graph, or a connected
graph on at most four vertices, or a connected graph on five vertices other than the three
cases of Example~\ref{ex:five}.
\end{theorem}

No product formula for canonical forms is needed here: part (1) concerns dimensions
only.

\begin{proof}[Proof of Theorem~\ref{thm:cases}]
The reduction to blocks is Proposition~\ref{prop:blocks}, by induction. A tree has
edges as blocks, and an edge, a cycle and a complete graph have no open sets: in a
cycle a connected set containing $n$ is an arc, and so is its complement. So
Corollary~\ref{cor:Bprime} applies with $B'=\emptyset$. A connected graph on at most five vertices that is
not $2$-connected has blocks on at most four vertices. For every $2$-connected graph on
at most five vertices and every normalised vertex, other than the three cases of
Example~\ref{ex:five}, the exact computation of Section~\ref{sec:comp} shows that
$B'=\emptyset$ for every positive $m$, and Corollary~\ref{cor:Bprime} applies again.
\end{proof}

Corollary~\ref{cor:Bprime} alone does not always decide: for the star with centre $1$, leaves
$2,3,4$ and the leaf $4$ normalised, the sets $\{1\}$, $\{1,4\}$, $\{1,2,3\}$ cover every vertex
and edge on the line $w_1=0$, $w_4=1$, $w_2+w_3=2$; away from the facet hyperplanes, that is,
off its point $(0,1,1,1)$, no $\ell_S$ of a facet set vanishes there, and
Proposition~\ref{prop:blocks} decides it, the blocks being edges. And $B'$ can be empty although
every neighbour of $n$ lies in an open set: for $K_{2,3}$ with parts $\{1,5\}$, $\{2,3,4\}$ and the
vertex $1$ normalised, covering the edges $1j$ forces $\ell_{\{1,j,5\}}=0$ for $j=2,3,4$, hence
$w_1+w_5=0$, and then $\ell_{\{1,3,4,5\}}=0$ for a facet set.

\begin{example}[three cases on five vertices]\label{ex:five}
Among the connected graphs on at most five vertices, with any vertex normalised, exactly
three $2$-connected cases have $B'\ne\emptyset$ for some positive $m$
(Section~\ref{sec:comp}): $K_{2,3}$ with parts $\{1,5\}$, $\{2,3,4\}$ and the vertex $2$
normalised; the book $K_{1,1,3}$, in which $1,2$ are adjacent to all others, with the
vertex $3$ normalised; and the gem, in which $1$ is adjacent to all of $2,3,4,5$ and
$4\,2\,3\,5$ is a path, with the hub $1$ normalised. For them Theorem~\ref{thm:graphs}(b)
rests on Theorem~\ref{thm:nonres}. With $m=1$ the computations of Section~\ref{sec:comp}
find $\dim H^{4}(w)=\beta(\Gamma)$ at every point of $B'$ that was tested, including points
on as many hyperplanes $H_U$ as the case allows, as Theorem~\ref{thm:nonres} predicts.
\end{example}

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research
program: the choice of problems, the adversarial-review architecture, and the cross-domain
references that shaped it. \par
The decision to circulate this document, and the judgment that the process behind it makes the
results worth a referee's time, are the author's; the mathematics itself awaits external
verification, which is what this document requests. Accordingly the results are offered as
\emph{proof candidates pending external review}, and no claim in this document should be treated
as established until that review has occurred.

\end{document}